\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,left=28mm,right=28mm,top=29mm,bottom=29mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{amssymb,tikz}
\usepackage[colorlinks=true,linkcolor=teal!70!black,citecolor=teal!70!black,urlcolor=teal!70!black]{hyperref}
\hypersetup{pdftitle={Deformation and recognition of the Campana core},
 pdfauthor={Mark Stander},pdfsubject={Algebraic geometry},
 pdfkeywords={Campana core, special varieties, deformations, orbifold multiplicities, Bogomolov sheaves}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rmk}[thm]{Remark}
\newtheorem{ex}[thm]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cO}{\mathcal O}
\newcommand{\cB}{\mathcal B}
\newcommand{\cX}{\mathcal X}
\newcommand{\cS}{\mathcal S}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\widetilde}
\newcommand{\wh}{\widehat}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\Exp}{\mathbb E}
\DeclareMathOperator{\ess}{ess}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ess}{Ess}
\DeclareMathOperator{\ord}{ord}
\title[Deformation and recognition of the Campana core]{Deformation and recognition of the Campana core}
\author{Mark Stander}
\email{mark.stander@gmail.com}
\date{1 January 2027}
\begin{document}
\lefthyphenmin=3 \righthyphenmin=3
\begin{abstract}
We construct a smooth projective family of simply connected threefolds
of Kodaira dimension two. The central fibre has Campana core dimension
one and every other fibre is special. The minimum multiplicity of a
fibre changes while the greatest common divisor remains one. This gives
a proposed counterexample to Campana's Conjecture~6.23 and to the
deformation-invariance clause of Conjecture~6.24. Three is the smallest
possible dimension for such a jump in the projective setting.
For proper holomorphic submersions with compact K\"ahler fibres we
prove that the loci where the core dimension is at least a given
integer are closed analytic. In smooth projective algebraic families
they are Zariski closed. A Grassmannian criterion recognises Bogomolov
lines at a single tensor order in each exterior degree. For curve bases
one can take order \(42\). Given the algebraic input, we also recover
the core field in the limit from observations of rational tensors.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
For a connected compact K\"ahler manifold \(X\), Campana's core
\(c_X:X\dashrightarrow C(X)\) separates the special general fibre from a
base of orbifold general type. We write
\[
                 \ess(X)=\dim C(X).
\]
The core is constant precisely when \(X\) is special. The orbifold structure
on the base matters even when that base is a projective line. Five fibres
in which every component has multiplicity at least two can make the
orbifold canonical divisor positive.

Campana's deformation conjecture \cite[Conjecture~6.23, p.~593]{Cam}
includes the assertion that \(\ess(X)\) is constant under smooth K\"ahler
deformation. On the following page he asks separately about upper and
lower semicontinuity. We address both questions for smooth families. Our
first result concerns the failure of lower semicontinuity.

\begin{mainthm}\label{ma}
There is a smooth projective family \(\pi:\cX\to U\) of simply connected
complex threefolds of Kodaira dimension two over a disc centred at \(0\) with
\[
           \ess(X_0)=1,\qquad \ess(X_t)=0\quad(t\in U\setminus\{0\}).
\]
There are morphisms \(f_t:X_t\to\PP^1\) with special general fibre.
On \(X_0\) exactly five fibres have minimum multiplicity two and each
has greatest common divisor of multiplicities one. All other minima,
including every minimum on \(X_t\) for \(t\ne0\), are one.
\end{mainthm}

The family is obtained by restriction from a smooth algebraic curve.
The change takes place in a pencil of cubics. One vertical curve persists,
but only at the central parameter is it the sole component of coefficient one
in its fibre. A quotient construction doubles the multiplicity above this
curve. A base change then produces five copies of the exceptional value.
Bartsch, Campana, Javanpeykar and Wittenberg
\cite[Theorems B and C]{BCJW} constructed threefolds with arbitrarily many
non-divisible fibres of minimum multiplicity two. We use the same principle
of replication by base change. The issue here is variation of the minimum
inside a smooth family.

The dimension is optimal among smooth projective families. The
example also changes the special length from two at the centre to
three elsewhere. In Campana's grading the essential algebra has
Hilbert function \(r+1\) at the centre and \(1\) elsewhere. Thus the
deformation assertion in \cite[Conjecture~6.24]{Cam} fails even
when both algebras are polynomial rings. Both rings satisfy the separate
finite-generation assertion. We give the calculations in
Sections~\ref{sec:core} and~\ref{sec:geometry}.

For \(1\le p\le\dim X\) let \(\cB_p(X)\) be the set of saturated line
subsheaves \(L\subset\Omega_X^p\) with Iitaka dimension \(\kappa(L)=p\).
We call them Bogomolov lines. A saturated inclusion has torsion-free quotient.

\begin{mainthm}\label{mb}
Let \(\pi:\cX\to S\) be a proper holomorphic submersion of complex manifolds
with connected compact K\"ahler fibres. For every \(p\) the locus
\[
                \{s\in S:\cB_p(X_s)\ne\varnothing\}
\]
is a closed analytic subset of \(S\). Consequently \(\ess(X_s)\) is upper
semicontinuous and the special locus is open. For a smooth projective
morphism with connected fibres over a complex algebraic variety these
closed loci are Zariski closed.
\end{mainthm}

In Theorem~\ref{ma} the locus \(\{\ess\ge1\}\) is the single point
\(\{0\}\). Thus it is closed as predicted by Theorem~\ref{mb}, but
fails to be open. In particular specialness is open in these families
and can be lost at a smooth limit.

The important point in Theorem~\ref{mb} is uniformity across the fibres.
A line with \(\kappa(L)=p\) gives many independent sections in high powers.
To take limits one needs to know \emph{which} powers work before choosing
a subsequence. We obtain such powers from Hacon--McKernan--Xu
\cite[Theorem C]{HMX}, in the form used by Bartsch--Javanpeykar--Rousseau
\cite[Theorem 3.1]{BJR}. Orthonormal systems give a direct proof of
ordinary closedness. To obtain analyticity we detect tensor identities
at finitely many moving points and impose a cohomological condition
for the prescribed values to come from global sections.

\begin{mainthm}\label{mc}
Let \(X\subset\PP^N\) be smooth, connected and projective. For each
\(p\) there are integers \(m,R>0\) for which the planes \(W\in\Gr(R,H^0(X,(\Omega_X^p)^{\otimes m}))\)
satisfying, at every complex point \(x\),
\begin{equation}\label{inc}
 \rk(\ev_x|_W)\le1,\qquad
 \ev_x(W)\subseteq\{v^{\otimes m}:v\in{\textstyle\bigwedge}^p T_x^*X\}
\end{equation}
form a closed locus equal, as a set, to
\[
              \coprod_{L\in\cB_p(X)}\Gr(R,H^0(X,L^m)).
\]
At the largest positive \(p\)
for which the locus is nonempty, the section ratios from the span of
the successful planes generate \(c_X^*\C(C(X))\).
For \(p=1\) one can take \(m=42\) and \(R=2\), independently of \(X\).
\end{mainthm}

The bound in \eqref{cut} uses an integer from uniform birationality.
We give no numerical value for that integer in general dimension.
Finiteness of the set of Bogomolov lines on a fixed projective variety
is known by \cite[Corollary B]{BJR}. We use a closed incidence that
does not require enumerating those lines.

Sections~\ref{sec:pencil}--\ref{sec:geometry} prove Theorem~\ref{ma}
independently of the later estimates. Section~\ref{sec:variants} gives
variations of the construction and computes symmetric differentials
for a non-isotrivial pencil. Sections~\ref{sec:lines}--\ref{sec:finite}
prove Theorems~\ref{mb} and~\ref{mc}. Section~\ref{sec:dictionary}
expresses the core field in terms of regularity of a countable collection
of rational tensors. Appendices~\ref{app:entropy}--\ref{app:gram} give
the local measurement arguments. These use samples on the whole variety
and keep the rational function field as input.

\section{A marked curve in a moving pencil}\label{sec:pencil}

\subsection{The criterion over a curve}
Suppose that \(f:Y\to B\) is a surjective morphism with connected fibres
from a smooth connected projective variety to a smooth projective curve.
For \(f^*b=\sum_i n_iF_i\), with distinct prime components, set
\begin{equation}\label{degree}
 m_f(b)=\min_i n_i,\qquad
 d(f)=2g(B)-2+\sum_{b\in B}\left(1-\frac1{m_f(b)}\right).
\end{equation}
The sum has finite support. We use Campana's infimum multiplicities
throughout. For the distinction between the two notions of multiplicity
on surfaces see also \cite{Cam05}. A modification of the source retains the old components as
strict transforms. A new component over \(b\) has order a sum of
nonnegative integer multiples of the old orders, with at least one
positive term. Thus the minimum is unchanged. A smooth projective curve
has a unique smooth projective birational model, so \eqref{degree}
computes the degree on the orbifold base of the fibration.

If the general fibre is special, Campana's dichotomy over a curve
\cite[Corollary 3.18]{Cam} gives
\begin{equation}\label{criterion}
       \ess(Y)=
       \begin{cases}1& d(f)>0,\\0& d(f)\le0.\end{cases}
\end{equation}
Indeed positive degree makes \(f\) the core. In the other case a
positive-dimensional general type fibration would factor through \(f\)
by \cite[Theorem 2.6]{Cam}. Connected general fibres force the resulting
map between curves to be birational, contradicting the degree computation.

\subsection{Nine ordered centres}
Let \(C\subset\PP^2\) be a smooth cubic with a flex \(O\) as origin and
flex tangent \(L\). Let \(U\) be a neighbourhood of \(O\) on \(C\), write
\(0=O\), and put
\[
 q_i(t)=[a_i]t,\qquad (a_1,\ldots,a_7)=(1,2,3,4,5,6,-21).
\]
After shrinking \(U\), these seven points are distinct and different
from \(O\) when \(t\ne0\). The excluded coincidences each occur on a
finite torsion subgroup. The divisor \(Z_t=\sum_i q_i(t)+2O\) belongs
to \(|\cO_C(3)|\), since \(\sum_i a_i=0\) and \(L|_C=3O\).
Choose a varying cubic \(G_t\) cutting out \(Z_t\), with \(G_0=3L\).
In fact the divisors define a map to this complete linear system. Locally
lift the map to nonzero sections, then lift sections to cubic forms by
surjectivity of restriction. Scaling and adding a multiple of the equation
of \(C\) prescribes the cube of an equation of \(L\) at \(0\).

Blow up \(\PP^2\times U\) successively along
\(q_1,\ldots,q_7,O,O\), always on the current strict transform of
\(C\times U\). Each centre is Cartier in that transform, which therefore
remains isomorphic to \(C\times U\). Each ambient blowup is smooth over
\(U\) by its relative coordinate charts. Write \(\cS\) for the resulting
family. In local coordinates with \(C=(y=0)\) the base ideal of the pencil
is of the form \((y,\prod_j(x-x_j(t)))\) up to units. Blowing up the next
section and removing the common exceptional factor deletes one linear
factor in the chart containing the strict transform of \(C\). In the
complementary chart the transformed generator coming from \(y\)
is a unit. This resolves the
pencil simultaneously, giving
\[
             p:\cS\longrightarrow\PP^1_u\times U.
\]

Write \(H\) for the pullback of a line, \(e_i\) for total exceptional
classes, and \(E_{i,t}\) for the strict transforms on the individual
surface \(S_t\). The pencil class is \(F=3H-\sum_{i=1}^9e_i\).
The last exceptional \(E_{9,t}\) is a section since \(F\cdot e_9=1\).
The section forces the finite factor of the Stein factorisation to have
degree one. The smooth member \(C\) gives genus one by adjunction.
The eighth exceptional has relative strict transform \(D\) with
\[
         [D_t]=e_8-e_9,\qquad D_t^2=-2,\qquad F\cdot D_t=0.
\]
In particular \(D_t\) is vertical.
The notation for strict transforms is fibrewise. For example, when
several centres coincide on \(C\), the restriction of a total exceptional
divisor can contain several of these curves. The last two centres lie
over \(O\) throughout, and the ninth section lies on the eighth
exceptional in the total family. Thus \(D\) is a smooth family of
rational curves.

\begin{lem}\label{mark}
On \(S_0\) the member over the value \(u_*\) of \(3L\) has \(D_0\) as
its unique component of coefficient one. Every other member on \(S_0\)
and every member on \(S_t\) for \(t\ne0\) has a coefficient-one component
different from \(D_t\).
\end{lem}
\begin{proof}
At the centre the first three blowups follow the contact of \(L\) with
\(C\). Subtracting one base factor at each blowup gives the first three
exceptional coefficients \(3-1=2\), \(3+2-1=4\), \(3+4-1=6\).
Only the last exceptional passes through each subsequent centre, so
the coefficient drops by one at each step. The ninth coefficient is zero.
Indeed on \(S_0\) we have \(E_{i,0}=e_i-e_{i+1}\) for \(1\le i\le8\)
in divisor classes, and \(\wt L=H-e_1-e_2-e_3\). The strict tangent
meets \(E_{3,0}\), since the successive contact orders before
separation are \(3,2,1\). Accordingly
\[
        3\wt L+\sum_{i=1}^8 b_i E_{i,0}\sim F,\qquad
        (b_1,\ldots,b_8)=(2,4,6,5,4,3,2,1).
\]
The support is the tree in Figure~\ref{graph}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=1.05cm,thick]
\draw (0,0)--(7,0) (2,0)--(2,1.05);
\foreach \x/\i/\v in {0/1/2,1/2/4,2/3/6,3/4/5,4/5/4,5/6/3,6/7/2}{
\node[circle,draw,fill=white,minimum size=6.5mm,inner sep=0pt] at (\x,0) {\(\v\)};
\node[below=4mm] at (\x,0) {\small \(E_{\i,0}\)};}
\node[circle,draw,fill=white,minimum size=6.5mm,inner sep=0pt] at (2,1.05) {\(3\)};
\node[right=4mm] at (2,1.05) {\(\wt L\)};
\node[circle,draw,very thick,fill=black!10,minimum size=6.5mm,inner sep=0pt] at (7,0) {\(1\)};
\node[below=4mm] at (7,0) {\small \(D_0\)};
\end{tikzpicture}
\caption{The fibre \(p_0^*u_*\). Each vertex gives the coefficient of
a curve of square \(-2\). The sum of the neighbouring coefficients is
twice the coefficient at each vertex.}\label{graph}
\end{figure}

On every other central fibre the section \(E_{9,0}\) meets a component
of coefficient one. For \(t\ne0\) the first exceptional \(E_{1,t}\)
is itself a section and is disjoint from \(D_t\). Its intersection
number one with any fibre proves the last assertion.
\end{proof}

The class \(H-e_1-e_2-e_3\) of \(\wt L\) ceases to be effective away
from \(0\). An effective representative would have a line as plane image
through the first three distinct points. Their sum is \([6]t\ne O\)
after shrinking, so they are not collinear. This illustrates why it
is useful to keep track of the persistent curve \(D\).

\section{Changing the minimum over the marked curve}\label{sec:cover}

We construct a smooth projective family \(\cV\to U\) and a morphism
\(h:\cV\to\cS\) over \(U\) with connected one-dimensional fibres.
For each prime curve \(R\subset S_t\) let \(\eps_t(R)\) denote the
least coefficient in \(h_t^*R\). Our aim is
\begin{equation}\label{target}
              \eps_t(D_t)=2,\qquad \eps_t(R)=1\quad(R\ne D_t).
\end{equation}
Two auxiliary branch curves will be needed to take square roots.
The resolution of the quotient will supply components of multiplicity
one over those curves.

\subsection{The branch divisors}
Let \(\mathcal T\to U\) denote the family after the first seven blowups
and let \(P\) be the section to be blown up eighth. Take relative
coordinates \(x,y\) along \(P\), with \(P=(x=y=0)\) and the current
transform of \(C\) given by \(y=0\). Write \(M\) for a sufficiently
high power of a relatively very ample line bundle on \(\mathcal T\).
We use additive notation and omit pullbacks of line bundles.

Choose two relative divisors in \(|2M|\) whose local equations near \(P\)
are graphs
\begin{equation}\label{jets}
         y=c_j(t)x^2+O(x^3),\quad j=1,2,\qquad
         c_1c_2(c_1-c_2)\ne0.
\end{equation}
We explain the simultaneous choices. The length-two condition
\((y,x^2)\) is intrinsic to the doubled section on the transform of
\(C\). On \(\mathcal T_0\) the system through this scheme has no other
base points for \(M\) sufficiently positive, and the full linear system
surjects onto second jets at \(P_0\). Nonvanishing of the \(y\)-derivative
and the conditions on the two quadratic coefficients are nonempty
open conditions. Bertini away from \(P_0\), also applied on the first
divisor, gives smooth curves meeting transversely there. The doubled
section is flat over \(U\). Relative Serre vanishing and base change
therefore give a vector bundle of the constrained sections near \(0\).
Extend the two chosen sections locally and shrink the base.

On the eighth blowup the graphs have equations \(y/x=c_j(t)x+O(x^2)\).
At the ninth centre their tangent directions are distinct from each
other and from that of the eighth exceptional. The last blowup thus
separates the two curves there and makes their strict transforms
\(A,B\) disjoint from \(D\). Smoothness and transverse intersection on
\(\cS\) persist after shrinking by properness. In relative divisor
classes we have
\begin{equation}\label{branch}
 A\sim B\sim 2M-e_8-e_9,\qquad D+A\sim D+B\sim 2(M-e_9).
\end{equation}
Here \(D\) has class \(e_8-e_9\), with \(e_8\) the total transform.
All the choices above can be made on a Zariski neighbourhood of \(O\)
before passing to a disc.

The original smooth curves on \(\mathcal T_t\) are connected by
ampleness, hence irreducible. Their transforms are horizontal since
\[
 A_t\cdot F=B_t\cdot F=2M\cdot(3H-e_1-\cdots-e_7)-2>0
\]
for \(M\) sufficiently positive. The class in parentheses is represented
on \(\mathcal T_t\) by the strict transform of \(C\).

\subsection{The normalised cover}
Take the two double covers defined by \eqref{branch}, with branch
divisors \(D+A\) and \(D+B\), and normalise their fibre product.
Write \(\cW\to\cS\) for the resulting cover. Let \(\sigma,\tau\)
be the respective sign changes and \(G=\langle\sigma,\tau\rangle
\simeq(\Z/2)^2\). The square classes are independent on every fibre,
as seen by their valuations at components of \(A_t\) and \(B_t\).
Thus each covering surface is connected of degree four.

The local models also check compatibility of normalisation with the
fibres in this construction. At a crossing of \(A,B\) the map is
\((r,s)\mapsto(r^2,s^2)\) in relative coordinates. At a point of just
one auxiliary branch curve there is a single root coordinate on each
local sheet. Along \(D\), after absorbing units by local analytic square
roots, the equations are \(r^2=x=s^2\). Normalisation gives the two
disjoint charts \(s=r\) and \(s=-r\), each with \(x=r^2\). The stabiliser
there is generated by \(\sigma\tau\). These descriptions, with \(t\)
unchanged, prove that \(\cW\to U\) is smooth.

Explicitly, before absorbing units, write \(r^2=x\alpha,\ s^2=x\beta\)
near \(D\). Adjoin \(v=rs/x\). The relations
\[
 v^2=\alpha\beta,\qquad rv=\alpha s,\qquad sv=\beta r
\]
give a finite algebra with local basis \(1,r,s,v\), independent over
the generic point. It is unchanged over \(x\ne0\) and splits analytically
into the two smooth charts just described. It is therefore the
normalisation. The same calculation on each fibre proves the claimed
compatibility without a general base change assumption on normalisation.

\subsection{The diagonal quotient}
Fix an elliptic curve \(E\) and \(0\ne a\in E[2]\). Let \(G\) act on \(E\)
by
\[
                 \sigma(z)=-z,\qquad \tau(z)=a-z .
\]
The involutions commute. Their product translates by \(a\), hence is
fixed-point free. Their individual fixed sets are nonempty and disjoint.
Form \(Q=(E\times\cW)/G\) for the diagonal action. The quotient is
projective over \(U\), since tensoring the translates of a relatively
ample bundle gives a linearised ample bundle and a positive power
descends. Let \(\cV\to Q\) be the blowup of the reduced singular locus
and \(h:\cV\to\cS\) the induced map.

\begin{prop}\label{cover}
The family \(\cV\to U\) is smooth and projective. The maps \(h_t\) have
connected fibres of pure dimension one, general fibre \(E\), and the
multiplicities in \eqref{target}.
\end{prop}
\begin{proof}
Off the branch locus the cover is a \(G\)-torsor. Along \(D\) the only
possible nontrivial stabiliser on the cover acts freely on \(E\), so the
map to the quotient is locally \'etale. The pullback of a base parameter
is \(r^2\), giving order two on every component there.

At a point with nontrivial stabiliser on the product, that stabiliser
is generated by one reflection, even over \(A\cap B\). For \(\sigma\),
take \(r\) normal to the ramification above \(A\), and a coordinate \(w\)
at a fixed point on \(E\) in which the involution is negation. The action
negates \(r,w\) and fixes the remaining coordinates. The quotient is a
smooth factor times
\[
             xy=z^2,\qquad x=r^2,\quad y=w^2,\quad z=rw.
\]
Here \(x\) cuts out \(A\) downstairs. At a crossing the other root
coordinate \(s\) is fixed and \(s^2\) cuts out \(B\). The calculation
for \(\tau\) interchanges \(A,B\).

The two reflection loci remain disjoint in the quotient since the
group is abelian and the stabilisers are different. In the displayed
germ the reduced singular locus is \(x=y=z=0\), smooth over \(U\).
Blow it up. At a crossing the two charts, suppressing the parameter,
have the following maps to \(S_t\).
\[
\begin{array}{c|c|c|c}
 \text{chart}&\text{relations}&\text{map}&\text{ideal over the crossing}\\ \hline
 y&z=yv,\ x=yv^2&(y,v,s)\mapsto(yv^2,s^2)&(yv^2,s^2)\\
 x&z=xu,\ y=xu^2&(x,u,s)\mapsto(x,s^2)&(x,s^2)
\end{array}
\]
They cover the exceptional conic because its homogeneous \(x,y\)
coordinates cannot vanish simultaneously. Off the crossings replace
\(s^2\) by an ordinary tangential coordinate. These are smooth charts
over \(U\), and the same charts resolve each fibre.

The divisor of \(x\) in the first chart has coefficient one on the
exceptional divisor \(y=0\) and two on the strict component \(v=0\).
The exceptional divisors dominate \(A_t\), even though the parameter
on the singular centre can ramify over a crossing. Each reflection has
four fixed points on \(E\), so such divisors exist over both auxiliary
curves. The generic point of every remaining prime curve except \(D_t\)
lies off the branch locus. This proves \eqref{target}.

Both displayed fibre ideals have height two. The charts away from
crossings have the same dimension property. At points with trivial
product stabiliser the quotient is locally \'etale and the map from the
product has one-dimensional fibres since the cover is finite.
Thus no divisor maps to a point of \(S_t\). Every
component of a fibre has dimension at least one by the dimension
inequality. Connectedness follows by Stein factorisation from the
connected general fibre and normality of \(S_t\).
\end{proof}

\section{The jump in the core}\label{sec:core}
\subsection{The core dimension in Theorem~\ref{ma}}
We first establish the assertions about the maps and their cores.
Simple connectivity and Kodaira dimension will be proved in
Section~\ref{sec:geometry}.

\begin{proof}[Proof of the jump]
Put \(g_t=p_t\circ h_t:V_t\to\PP^1_u\). The composite has connected
fibres. For a general \(u\) the elliptic curve \(P_{t,u}=p_t^{-1}(u)\)
misses \(D_t\) and the crossings of \(A_t,B_t\), and meets the
two horizontal curves transversely. Generic smoothness gives a smooth
surface \(Y=g_t^{-1}(u)\) with connected fibres over \(P_{t,u}\) and
general fibre \(E\). At a transverse intersection with \(A_t\) take
\(x\) normal to \(A_t\) and \(p_t-u\) as the second coordinate on
the surface. These are coordinates precisely by transversality.
Setting the second coordinate equal to zero leaves \(x=yv^2\) in
the resolution chart. Thus the exceptional curve \(y=0\) still has
coefficient one. The same holds over \(B_t\), and the map is smooth
elsewhere. The orbifold degree over the elliptic curve is zero.
Applying \eqref{criterion} with special fibre \(E\) shows that \(Y\)
is special.

For \(p_t^*u=\sum_i n_iR_i\) we have
\begin{equation}\label{minimum}
                    m_{g_t}(u)=\min_i n_i\eps_t(R_i).
\end{equation}
Indeed every prime divisor in \(g_t^*u\) dominates exactly one \(R_i\)
by Proposition~\ref{cover}, and its coefficient is \(n_i\) times its
coefficient in \(h_t^*R_i\). In Figure~\ref{graph} only the contribution
of \(D_0\) to the minimum changes, from one to two. The minimum above
\(E_{1,0}\) is two and that above \(\wt L\) is three, since
\(\eps_0\) is one on both curves. Thus the greatest common divisor
in \(g_0^*u_*\) is one. By
Lemma~\ref{mark} all other minima are one, including every minimum at
a noncentral parameter.

Choose two distinct smooth values of \(g_0\) away from \(u_*\).
Also avoid singular values of \(p_0\), critical values of its restrictions
to \(A_0,B_0\) and the images of their crossings. This excludes only
finitely many values. Smoothness on the central fibre implies relative
smoothness there by the differential criterion, since the total
spaces are smooth over \(U\). The bad loci have closed images by
properness. Shrink \(U\) so the choices remain good and also avoid
\(p_t(D_t)\). Take a degree-five map
\(b:\PP^1_v\to\PP^1_u\) given in suitable coordinates by
\(v\mapsto v^5\), branched just at these values. Form
\[
       \cX=\cV\times_{\PP^1_u}\PP^1_v,\qquad f_t:X_t\to\PP^1_v .
\]
Off the ramification locus the map to \(\cV\) is \'etale. Around that
locus the map to \(\PP^1_v\times U\) is a base change of a smooth map.
Thus \(\cX\to U\) is smooth and projective. The fibres of \(f_t\) are
connected by base change at complex points, so \(X_t\) is connected.
The general fibre remains special.

Ramification over the two smooth values creates no multiple fibre.
The five inverse images of \(u_*\) are unramified. We obtain
\[
     d(f_0)=-2+5(1-1/2)=\tfrac12,\qquad d(f_t)=-2\quad(t\ne0).
\]
Formula~\eqref{criterion} gives the asserted core dimensions.
\end{proof}

\begin{rmk}\label{abelian}
The tower of two genus-one fibrations has a special surface as general
fibre over the line. This surface contains rational curves. In fact
\(A_t\cdot F=2M\cdot F-2>0\) for our sufficiently positive choice of
\(M\), and the transverse slices over \(A_t\cap P_{t,u}\) contain the
exceptional conics of Proposition~\ref{cover}. Consequently the general fibre
is not an abelian surface.
For an abelian fibration over a curve, a fibre with greatest common
divisor one has a component of multiplicity one
\cite[Theorem 1.1 and Corollary 1.3]{CKV}.
\end{rmk}

\subsection{A tensor calculation on the same family}\label{sub:tensors}
Let \(Z=b^{-1}(u_*)\) be the reduced divisor of five points.
The space \(H^0(\PP^1_v,2K_{\PP^1_v}+Z)\) has dimension two, since
the line bundle has degree one. Its sections are quadratic differentials
with at most simple poles on \(Z\). At a component of multiplicity \(e\),
a simple pole pulls back with order
\[
                      2(e-1)-e=e-2.
\]
This follows in a normal coordinate from differentiating \(z^e\).
Both sections therefore pull back to holomorphic tensors on \(X_0\)
and their ratio recovers \(f_0\). On \(X_t\) for \(t\ne0\), every
nonzero such differential has a pole somewhere, since \(2K_{\PP^1}\)
has no sections. That pole survives on a component of multiplicity one.
The dimension of the space of regular pullbacks in this particular
system drops from two to zero. Proposition~\ref{allpowers} below
computes all symmetric powers for a non-isotrivial choice of pencil. The exclusion of all general type fibrations on
\(X_t\) came from \eqref{criterion}.

\subsection{The essential algebra}
\begin{cor}\label{essential}
In the family of Theorem~\ref{ma}, Campana's graded essential algebra
is a polynomial ring on two degree-one generators at \(0\) and on one
degree-one generator elsewhere. In particular its Hilbert function
is not deformation invariant.
\end{cor}
\begin{proof}
By \cite[Definition~1.6, Remark~1.12 and Definition~3.5]{Cam},
\(\Ess(X)\) is the canonical algebra of the orbifold base of the
core, graded after clearing the multiplicities by their least common
multiple. At \(0\) the core is \(f_0\) and this integer is two. Thus
\[
  \Ess(X_0)_r=H^0\bigl(\PP^1,r(2K_{\PP^1}+Z)\bigr),\qquad r\ge0 .
\]
This is the section ring of \(\cO_{\PP^1}(1)\), of Hilbert function
\(r+1\). The nearby core is a point and its graded pieces all have
dimension one, with the usual multiplication. Both rings are finitely
generated. Their growth differs even on passing to Veronese subrings.
\end{proof}

\subsection{Optimal dimension}
\begin{cor}\label{optimal}
Three is the least fibre dimension in which the core dimension can
vary in a smooth projective family of connected varieties.
\end{cor}
\begin{proof}
For curves the genus determines the answer. For smooth projective
surfaces, \cite[Corollary~3.32]{Cam} gives \(\ess=2\) when \(\kappa=2\).
For \(\kappa\le1\) the value is zero if the fundamental group is
virtually abelian and one otherwise. In a smooth projective family
over a disc, Siu's invariance of plurigenera fixes \(\kappa\)
(see \cite[Theorem~1]{Paun} with trivial twist), and Ehresmann's
theorem fixes the fundamental group. This gives local constancy on
smooth bases by restriction to discs. For a reduced singular base
pull back to resolutions of the components and descend local
constancy by proper surjectivity. The preceding construction attains
dimension three.
\end{proof}

\section{Topology and the successive reductions}\label{sec:geometry}

For any integer \(d\ge1\) use the same construction with \(v\mapsto v^d\)
in the chosen coordinates. Write \(X_{d,t}\) for the resulting threefold,
\(f:X_{d,t}\to\PP^1_v\) for its fibration and \(Z_d=b^{-1}(u_*)\).
Here \(d=1\) means the identity. The previous proof gives orbifold
degree \((d-4)/2\) at \(t=0\) and \(-2\) otherwise. Thus the jump
occurs exactly for \(d\ge5\). In that range the central essential
algebra is the section ring of \(\cO_{\PP^1}(d-4)\).

Fix \(t\) and put
\[
 S'=S_t\times_{\PP^1_u}\PP^1_v,\qquad
 \phi:S'\to S_t,\qquad p':S'\to\PP^1_v,\qquad h':X_{d,t}\to S'.
\]
The choices of branch values ensure that \(S'\) is smooth. Use primes
for the pullbacks of \(A_t,B_t,D_t\), and write \(F'\) for a fibre class
of \(p'\). The curves \(A',B'\) are smooth and transverse to one
another. The charts of Proposition~\ref{cover} are unchanged at their
crossings and over \(D'\). At a branch value of \(b\) on an auxiliary
curve, transversality makes the base change a substitution in the
tangential coordinate. Thus \(h'\) is equidimensional with connected
fibres, with minimum two on the components of \(D'\) and one elsewhere.

\subsection{Fundamental groups}
\begin{prop}\label{simply}
Every \(X_{d,t}\) is simply connected and weakly special.
\end{prop}
\begin{proof}
We use \cite[Lemma~8.2]{BCJW}. For a proper surjective morphism
\(T\to B\) of connected complex manifolds with connected fibres and
no divisible fibres in codimension one, the sequence
\[
     \pi_1(T_y)\longrightarrow\pi_1(T)\longrightarrow\pi_1(B)
                \longrightarrow 1
\]
is exact for \emph{every} \(y\in B\). The hypothesis asks that the coefficients above each prime
divisor of the base have greatest common divisor one. We shall use singular fibres twice.

Work first at \(t=0\). The pullback of the ninth section gives a
section of \(p'\), so every fibre has gcd one. Over any point of
\(Z_d\) the reduced fibre is the tree of rational curves in
Figure~\ref{graph}. It is simply connected, and the exact sequence
gives \(\pi_1(S')=1\).

Write \(D'=\coprod_{i=1}^d D_i\) and \(S^\circ=S'\setminus D'\).
Meridians of the \(D_i\) normally generate \(\pi_1(S^\circ)\).
Indeed a disc contracting a loop in \(S'\) may be made transverse
to the curves relative to its boundary, then punctured at the
intersections. Each \(D_i\) has a neighbouring copy of \(E_{7,0}\)
meeting it transversely once and disjoint from the other \(D_j\).
A meridian contracts on this rational curve minus the intersection
point. Hence \(\pi_1(S^\circ)=1\).

Restrict \(h'\) to \(S^\circ\). This map remains proper by base
change and has no divisible fibres in codimension one. Over a
general point of \(A'\) its reduced fibre is a tree. Indeed the
two local sheets corresponding to the other root are exchanged,
so on one sheet we take the quotient by \(\sigma\). The central
component is \(E/\langle\sigma\rangle\simeq\PP^1\). The four fixed
points of the reflection give four disjoint exceptional conics,
each meeting the central component once by the chart \(x=yv^2\).
The sequence gives \(\pi_1((h')^{-1}S^\circ)=1\).
Every loop in \(X_{d,0}\) can be moved off the omitted analytic
subset by general position. Thus \(\pi_1(X_{d,0})=1\), and Ehresmann's
theorem gives the result for every \(t\).

Weak specialness means that no connected finite \'etale cover
dominates a positive-dimensional variety of general type by a
rational map. Here every such cover is trivial. A dominant map of
this kind would, after resolution and Stein factorisation, give a
general type fibration, since a generically finite cover of a
general type variety is of general type. By \cite[Theorem~2.6]{Cam}
it would factor through \(f\). A projective line cannot dominate
a positive-dimensional variety of general type.
\end{proof}

\subsection{The Iitaka map}
\begin{prop}\label{tower}
For every \(d\ge1\), \(\kappa(X_{d,t})=2\) and \(h'\) is its Iitaka
fibration up to birational equivalence. The general surface fibre
of \(f\) has Kodaira dimension one.
\end{prop}
\begin{proof}
Omit the index \(t\) on the original surface and its branch curves.
For the finite map \(W\to S\) the ramification index is two on
each of \(A,B,D\), with the common branch \(D\) counted once.
The diagonal quotient \(E\times W\to Q\) is unramified in codimension
one because each product fixed locus has codimension two.
The quotient is Gorenstein by the local equations. Since \(K_E\)
is trivial, the ramification formula on \(W\) gives, after pullback
to \(E\times W\), the same class for \(K_Q\) and for the pullback
from \(S\) of \(K_S+(A+B+D)/2\). Taking the finite norm after
clearing denominators gives rational linear equivalence on \(Q\).
The resolution is crepant by adjunction, since locally a hypersurface
of multiplicity two is blown up along a smooth centre of codimension
three in the ambient space. Hence
\[
        K_V\sim_{\Q}h^*\bigl(K_S+(A+B+D)/2\bigr).
\]
The maps to the line are smooth at the two chosen branch values.
Consequently the ramification of \(X_{d,t}\to V\) is the pullback
of that of \(\phi\) under \(h'\). This gives
\begin{equation}\label{canonical}
 K_{X_{d,t}}\sim_{\Q}(h')^*
 \bigl(K_{S'}+(A'+B'+D')/2\bigr),\qquad K_{S'}\sim(d-2)F',
\end{equation}
where the second identity uses \(K_S\sim-F\) and ramification of
class \((2d-2)F'\).

Write \(\rho:S\to\mathcal T_t\) for the last two blowups. By
\eqref{branch} and the formula for the canonical divisor of a blowup,
\[
 K_S+(A+B)/2\sim\rho^*(K_{\mathcal T_t}+2M).
\]
Take \(M\) sufficiently positive that \(K_{\mathcal T_t}+2M\)
is ample throughout the family. Its pullback under \(\rho\circ\phi\)
is big. Adding the effective ramification and \(D'/2\) preserves
bigness. The projection formula and \((h')_*\cO=\cO_{S'}\) now
give the first assertion. By adjunction on a general surface fibre,
its canonical divisor is rationally equivalent to the pullback of
a divisor of positive degree on the elliptic curve, since
\((A'+B')\cdot F'>0\). This proves the second assertion.
\end{proof}

This finishes the proof of Theorem~\ref{ma} by taking \(d=5\).

\begin{cor}\label{length}
For \(d\ge5\), the special dimensions \(s^k\), starting at \(k=0\),
and the special length \(\lambda\) of \cite[Definition~6.19]{Cam} are
\[
\begin{array}{c|cc}
 & (s^0,s^1,s^2,s^3,\ldots)&\lambda\\ \hline
 t=0 &(3,2,1,1,\ldots)&2\\
 t\ne0 &(3,2,1,0,0,\ldots)&3 .
\end{array}
\]
\end{cor}
\begin{proof}
Each step first takes the orbifold rational reduction and then the
Iitaka fibration of the resulting orbifold base. The rational reduction
is the identity for nonnegative Kodaira dimension. Thus the first
step is \(h'\). Its orbifold boundary is \(D'/2\), since the
exceptional components over \(A',B'\) have coefficient one.
This differs from the divisor used in \eqref{canonical}.
As \(\kappa(S')=1\), this model is admissible by
\cite[Proposition~1.14]{Cam}.
The divisor \((d-2)F'+D'/2\) has Iitaka fibration \(p'\).
Indeed, for \(k>0\),
\[
  2k(d-2)F' \le 2k(d-2)F'+kD'
       \le 2k(d-2)F'+k(p')^*Z_d .
\]
The outer systems come from the line by connectedness, and the
smaller one already gives a birational map of the line. Hence all ratios
come from the line and generate its field. The second step gives
\(f\). Its orbifold curve has positive degree at \(0\) and negative
degree elsewhere. The next rational reduction therefore has dimension
one and zero respectively, and the ensuing Iitaka step preserves
those dimensions. The length is the first \(k\) with \(s^k=s^{k+1}\).
\end{proof}

\begin{rmk}
The fibres can also be identified as polarised symplectic manifolds.
Use a relative projective embedding over the disc and trivialise
the smooth family along a path. The restricted Fubini--Study forms
vary smoothly in a fixed cohomology class, being restrictions of one
closed form. Indeed, writing the form on the product with the interval as
\(\omega_s+\dd s\wedge\alpha_s\), closedness gives
\(\partial_s\omega_s=\dd_X\alpha_s\). The flow of the vector field
defined by \(\iota_{v_s}\omega_s=-\alpha_s\) identifies the forms
by Moser's argument.
\end{rmk}

\section{Variations of the construction}\label{sec:variants}
\subsection{Moving the marked points and the parameter locus}
\begin{prop}\label{six}
A smooth projective family of simply connected threefolds over a
smooth six-dimensional base can have an isolated nonspecial fibre.
Locally on a smooth analytic base germ one may prescribe as the
nonspecial locus any common zero set of at most six holomorphic
functions vanishing at the marked point.
\end{prop}
\begin{proof}
Near the origin in the sixfold product \(C^6\) choose \(q_1,\ldots,q_6\)
independently on the cubic. Put \(q_7=-\sum_{i=1}^6 q_i\) in the
elliptic group and keep \(q_8=q_9=O\). The divisor still belongs
to \(|\cO_C(3)|\). All centres are sections, Cartier on the successive
transforms of the cubic. The factor deletion in Section~\ref{sec:pencil}
works over this base, including on every partial diagonal. The
relative generation, smoothness and transversality arguments require
only shrinking about the origin. The quotient charts preserve all
parameter coordinates. Take \(d=5\).

Away from the origin some centre lies over a point \(Q\ne O\).
Use the last index among all centres at \(Q\). Its exceptional
curve on this surface is untouched by later blowups, meets \(F\)
once and is disjoint from \(D\). Hence it supplies the required
section even when all points away from \(O\) occur with repetitions.
The central calculation is unchanged and the proof of
Proposition~\ref{simply} applies by smooth local triviality.
For the last assertion use a local coordinate at \(O\) to turn the
given functions, completed by zeros, into six parameters and pull
back. The assertion concerns the underlying set.
\end{proof}

\begin{cor}
For any \(r\ge1\) there is a smooth projective family of simply
connected \(3r\)-folds with a jump of core dimension from zero
to \(r\).
\end{cor}
\begin{proof}
Use \(r\) independent copies of Theorem~\ref{ma}. Where exactly
\(j\) parameters vanish, take the product of the \(j\) central
core maps, ignoring the remaining factors. Its general fibre is
special by \cite[Example~2.12]{Cam}, so the core factors through
this map by \cite[Theorem~2.6]{Cam}. For \(j>0\) the saturated line
of the pullback of top forms on \((\PP^1)^j\) has at least
\((k+1)^j\) sections in degree \(2k\). Indeed take products of
the pulled-back quadratic systems in Section~\ref{sub:tensors},
wedging the \(j\) base directions in each slot. The \(j\)
coordinate ratios are algebraically independent. This line has
Iitaka dimension \(j\) by Bogomolov's bound, giving the reverse
inequality by \eqref{max} below. Restrict to the diagonal.
\end{proof}

\begin{rmk}[Other bases and singular limits]
Any prescribed reduced divisor \(Z_d\) of degree \(d\) on the new
line can occur over \(u_*\). Put \(u_*=0\), write \(F_0\) for a
binary form with this zero divisor and use \([F_0:G]\) for a general
form \(G\) of the same degree. Avoid common zeros, require \(G\)
square-free and require simple roots of \(F_0-cG\) at each forbidden
finite value \(c\ne0\). These are finitely many nonempty open
conditions. The preceding arguments apply since all ramification
is over good values. One can also use a degree-two map from an
elliptic curve to the original line, moving the branch values
away from the same finite set. The orbifold degrees are then one
at the centre and zero elsewhere, giving the same jump with an
elliptic core curve at the centre.

For a singular limit as in the question on p.~594 of \cite{Cam},
blow up the total space of Theorem~\ref{ma} at a point of \(X_0\).
The central fibre is reduced with normal crossings. Its components
are the blowup of \(X_0\) at the point and \(\PP^3\), meeting along
\(\PP^2\). The first component is nonspecial by birational invariance.
All nearby fibres are unchanged.
\end{rmk}

\subsection{Symmetric differentials}
Let \(L_f\) denote the saturation of the pullback of the canonical
bundle of a curve in the cotangent bundle of the source.

\begin{prop}\label{allpowers}
For every \(m\ge1\) the maps \(f:X_{d,t}\to\PP^1_v\) satisfy
\begin{equation}\label{powers}
 h^0(X_{d,t},L_f^m)=
 \begin{cases}
 \max\{0,1-2m+d\floor{m/2}\}&t=0,\\
 0&t\ne0 .
 \end{cases}
\end{equation}
If the elliptic pencil \(p_t\) is non-isotrivial, the inclusion
\(L_f^m\subset\Sym^m\Omega^1_{X_{d,t}}\) induces an isomorphism
on global sections.
\end{prop}
\begin{proof}
For a fibration \(f:X\to B\) as in Section~\ref{sec:pencil},
divide a section of \(L_f^m\) by the pullback of a rational
\(m\)-differential on \(B\) which is regular and nonvanishing over
a smooth open of the map. On its inverse image this quotient is a
regular function, so descends by \(f_*\cO_X=\cO_B\). Thus the section
is rationally the pullback of an \(m\)-differential \(\eta\).
At a component of multiplicity \(e\) over \(b\), its exact order
is \(m(e-1)+e\,\ord_b\eta\). The smallest \(e\) imposes the strongest
condition. Testing along divisors suffices by saturation, as in
Lemma~\ref{sat} below. Consequently
\[
 H^0(X,L_f^m)=
 f^*H^0\left(B,mK_B+\sum_b\floor{m(1-1/m_f(b))}\,b\right).
\]
The degree on the line gives \eqref{powers}.

For the second assertion put \(W'=W_t\times_{S_t}S'\) with covering
map \(\psi:W'\to S'\). The transversality conditions on the branch
values give the same smooth cover charts as before. Pull a holomorphic
symmetric \(m\)-differential back by the dominant rational map
\(E\times W'\dashrightarrow X_{d,t}\). The map is defined in
codimension one by properness. Since the source is smooth, the pulled-back
tensor extends across the indeterminacy locus by Hartogs' theorem. This pullback is injective by generic separability.
For a fixed nonzero invariant differential \(\dd w\) on \(E\) the product
splitting and compactness of \(E\) give the expansion
\[
       \sum_{i=0}^m(\dd w)^i\beta_{m-i},\qquad
       \beta_{m-i}\in H^0(W',\Sym^{m-i}\Omega^1_{W'}).
\]

Take a general ramification point above \(A'\) or \(B'\), with
normal and tangential coordinates \(r,s\). Here the coordinate \(s\)
comes from the base, since we work away from crossings. Centre a primitive \(w\)
at a fixed point of the corresponding reflection. Write
\[
 \beta_{m-i}=\sum_{k=0}^{m-i} b_{ik}(r,s)(\dd r)^k(\dd s)^{m-i-k}.
\]
On the \(x\)-chart of Proposition~\ref{cover}, \(x=r^2\) and \(w=ru\).
Off \(r=0\) substitute
\(\dd r=\dd x/(2r)\) and \(\dd w=u\,\dd r+r\,\dd u\).
The coefficient of \((\dd x)^j(\dd s)^{m-j}\) with no \(\dd u\)
is
\[
                (2r)^{-j}\sum_{i+k=j} u^i b_{ik}(r,s).
\]
It is regular at the generic point of the exceptional divisor because
the original tensor is regular on the resolution. Since the coefficients
\(b_{ik}\) are independent of \(u\), comparison of the powers of \(u\)
in each negative Laurent coefficient gives \(r^{i+k}\mid b_{ik}\).
In particular, via the inverse differential of \(\psi\) off ramification,
\(\beta_{m-i}\) defines a section of
\(\psi^*\Sym^{m-i}\Omega^1_{S'}\) vanishing along the auxiliary
ramification to order at least \(i\). We use this only away from
\(D'\) and the crossings, where the divisorial calculation suffices.

Let \(P\) be a general smooth fibre of \(p'\). Each component of
\(\psi^{-1}P\) maps onto \(P\) and meets ramification, since
\(A'\cdot P>0\) and all sheets above \(A'\) ramify. The conormal
sequence on \(P\) expresses \(\Omega^1_{S'}|_P\) as an extension of
\(\cO_P\) by \(\cO_P\). Its symmetric powers, also after pullback,
have filtrations by trivial lines. Twisting by the negative of a
nonempty effective divisor kills all their sections. Hence for \(i>0\)
the corresponding \(\beta_{m-i}\) vanish along these inverse images,
and therefore identically as \(P\) varies.

The remaining term is invariant under \(G\). In the base frame
\(\dd x,\dd s\) its coefficients are regular by the same divisibility
and even in \(r\). It therefore descends to a regular symmetric
differential near \(P\) on \(S'\). Nonconstant \(j\)-invariant
persists under finite base change. Its differential is generically
nonzero. A zero Kodaira--Spencer class would give a trivial first-order
deformation and hence zero derivative of \(j\). Thus the class is
nonzero for general \(P\)
and the conormal extension is nonsplit. By
\cite[Proposition~6.2(1)]{Cam24} its \(m\)-th symmetric power has
just one section up to scalar, the \(m\)-th power of the base direction.
This concerns the restriction of the ambient bundle to \(P\).
Thus our original tensor lies generically in the line generated by
the \(m\)-th power of a differential from the final base curve.
Saturation gives the result.
\end{proof}

\begin{cor}\label{four}
There is a smooth projective family of simply connected special
threefolds whose graded algebra of symmetric differentials is a
polynomial ring on one generator of degree two on the central fibre
and consists only of constants elsewhere.
\end{cor}
\begin{proof}
Take \(d=4\). Choose the initial cubic with affine equation
\(y^2=x^3+x\) and flex at infinity. The central pencil has affine
members \(y^2=x^3+x+u\) in a suitable coordinate, so its
\(j\)-invariant varies. Two smooth members with distinct invariants
retain this property near the centre. The orbifold degrees are
zero and \(-2\), so all fibres are special. Apply
Propositions~\ref{simply} and~\ref{allpowers}. The powers of any
nonzero central quadratic differential span the one-dimensional
spaces in even degrees.
\end{proof}

\begin{rmk}
In the conventions of \cite[Definition~1.3]{Cam24}, the preceding
values give \(\kappa_1^*=-2\) at the centre and \(-3\) elsewhere.
Simple connectivity gives augmented irregularity \(q'=0\). Already
the central quadratic differential contradicts the prediction
\(\kappa_1^*=q'-\dim X\) of \cite[Conjecture~1.8]{Cam24} for
special varieties. This last observation also follows from the
degree-four K3 fibration of \cite[Theorem~C]{BCJW}. Its general
fibre is simply connected and special. Apply \cite[Lemma~8.2]{BCJW},
\eqref{criterion} and the pullback of a quadratic differential with
four simple poles. The point of Corollary~\ref{four} is the variation
of the entire algebra in a smooth family.
\end{rmk}

\section{Uniform sections of Bogomolov lines}\label{sec:lines}

We return to an arbitrary connected compact K\"ahler manifold \(X\)
of dimension \(n>0\). Write \(E_p=\Omega_X^p\) and \(L^m=L^{\otimes m}\).
A fibration is understood to have connected general fibre. For a
meromorphic fibration we work on holomorphic models. A general type
fibration has base of orbifold general type, with the multiplicities
computed on a suitable model.

\subsection{Geometric input}
The Bogomolov bound gives \(\kappa(L)\le p\) for a line in \(E_p\).
In the equality case the Bogomolov--Campana correspondence identifies
the saturated line with the saturation of the pullback of top forms
from the base of its Iitaka fibration. The corresponding fibrations
are precisely those of general type \cite[Theorems 2.25--2.26]{Cam}.
Every such fibration factors through \(c_X\). In particular
\begin{equation}\label{max}
 \ess(X)=\max\bigl(\{0\}\cup\{p:\cB_p(X)\ne\varnothing\}\bigr)
\end{equation}
by \cite[Corollary 5.14 and Remark 5.15]{Cam}. At a positive maximum
the line is unique. Indeed a generically finite factor between bases
of equal dimension has degree one by connectedness of the general fibres.

\begin{lem}\label{sat}
Let \(E\) be a holomorphic vector bundle on a smooth connected manifold.
A nonzero section of \(E^{\otimes m}\) generically proportional to a
pure power determines a unique saturated line \(L\subset E\).
Every holomorphic section of \(E^{\otimes d}\) lying generically in
\(L^d\) is a section of \(L^d\).
\end{lem}
\begin{proof}
Contract all but the first tensor slot against local duals. Saturate the
rank-one image in \(E\). The result is reflexive by the depth criterion
since the quotient is torsion free, hence invertible on a smooth space.
This gives the unique saturated extension of the generic direction.
At a prime divisor a generator has a unit coordinate in a local frame.
Its \(d\)-th tensor power still has a unit coordinate. A proportional
holomorphic section therefore has no pole as a section of \(L^d\).
Extension across codimension at least two finishes the proof.
\end{proof}

In particular no global choice of an \(m\)-th root is necessary.
The power cone, including zero, is closed since it is the affine cone
over a Veronese variety in the symmetric tensors. For \(E=E_p\), the
test concerns tensor powers of \(p\)-forms, with no requirement that
the \(p\)-forms be exterior products of one-forms.

\begin{lem}[Uniform order]\label{uniform}
There is an integer \(M=M(p)>0\) such that, for every \(L\in\cB_p(X)\),
ratios of sections in \(H^0(X,L^M)\) generate the pullback of the
meromorphic function field of its connected Iitaka base. Moreover
\begin{equation}\label{growth}
                  h^0(X,L^{Mk})\ge\binom{k+p}{p}\qquad(k\ge1).
\end{equation}
\end{lem}
\begin{proof}
Choose a neat prepared model \(f:X'\to Y\) of the corresponding
fibration with a modification \(\mu:X'\to X\). We require \(Y\)
smooth projective, discriminant supported on a simple normal crossing
divisor, and every prime divisor sent by \(f\) into codimension at
least two to be \(\mu\)-exceptional.

We recall the model choice because the original \(X\) may be
nonprojective. The Iitaka base has a projective model. Starting with
the resolved graph over this model, use the flattening construction
in \cite[Lemma 1.3 and Corollary 1.13]{Cam}. The modifying base is
Moishezon, so a smooth projective modification can be taken to dominate
it. Resolve the bad locus on that projective base, retaining the
isomorphism over a dense open of smoothness. Flatness persists after
base change. The main transform is equidimensional, since it dominates
the base and lies inside a flat family of the expected relative dimension.
Thus the inverse image there of a subset of codimension at least two
has codimension at least two. On resolving this transform, any divisor
above such a subset maps to a set of dimension at most \(n-2\) in
the transform, hence also in \(X\) by the proper projection. The
resolution can be taken unchanged over the smooth open, so the
discriminant remains supported on the chosen divisor. Divisors on
the smooth projective base are algebraic.

Write \(m_D\) for the minimum coefficient among components of \(f^*D\)
dominating a prime divisor \(D\) on \(Y\), and put
\[
                   \Delta=\sum_D(1-1/m_D)D.
\]
Since the fibration is of general type, \(K_Y+\Delta\) is big. The pair
is log canonical with standard coefficients. Theorem C of \cite{HMX},
as formulated in \cite[Theorem 3.1]{BJR}, gives a single \(M=M(p)\)
for which \(\floor{M(K_Y+\Delta)}\) defines a birational map.

A section of this divisor is a meromorphic \(M\)-fold tensor power of
a top form with pole order bounded by \(\floor{M(1-1/m_D)}\) at \(D\).
At a component of multiplicity \(e\) dominating \(D\), a base parameter
pulls back to a unit times a local equation to power \(e\). The top
differential contributes at least \(e-1\) zeros. The order after
pullback is at least
\begin{equation}\label{floor}
      M(e-1)-e\floor{M(1-1/m_D)}\ \ge\ M(e/m_D-1)\ \ge\ 0 .
\end{equation}
Horizontal divisors give no poles. The remaining divisors are
\(\mu\)-exceptional. Restrict to the isomorphism locus of \(\mu\)
and extend across its complement in \(X\), of codimension at least two.
Lemma~\ref{sat} puts the resulting tensors in \(H^0(X,L^M)\).
This calculation works without divisibility of \(M\) by every \(m_D\).
Compare \cite[Corollary 1.24]{Cam} and \cite[Proposition 2.9]{BJR}.

The ratios from the base generate its field by birationality.
Conversely the ratio of two sections of any common degree lies in
the Iitaka field. Indeed \(a/b=(ab^{r-1})/b^r\) for every \(r>0\),
so one can use a sufficiently divisible degree. Finally,
choose \(p+1\) degree-\(M\) sections with algebraically independent
ratios to the first. The monomials of total degree \(k\) in these
sections are linearly independent, which gives \eqref{growth}.
\end{proof}

\section{Limits of systems of sections}\label{sec:limits}
\subsection{A bound in local coordinates}
We first give a direct upper bound for lines of smaller Iitaka dimension.
It also yields a single tensor order locally in an analytic family.

\begin{lem}\label{jetslem}
Let \(E\) be a holomorphic vector bundle in a proper holomorphic
submersion with connected fibres \(X_s\). Locally on the base there
exist \(A>0\) and an integer \(J>0\) such that every line
\(L\subset E|_{X_s}\) with \(\kappa(L)<p\) satisfies
\[
            h^0(X_s,L^m)\le J\binom{\ceil{Am}+p-1}{p-1}
                       \qquad(m\ge1).
\]
\end{lem}
\begin{proof}
Trivialise \(E\) on \(J\) relative coordinate polydiscs of fibre
radius four whose concentric unit polydiscs cover nearby fibres.
Such a finite choice around a given fibre suffices by properness.
Compare a smooth Hermitian metric with the trivial ones on polydiscs
of radius three. After shrinking, the comparison in either direction
on tensor powers costs at most \(C^m\), with \(C\ge1\).

Suppose the system \(|L^m|\) is nonempty. In each chart choose a point
within radius \(1/4\) of its centre where the inclusion has rank one,
the system is defined and its map has maximal differential rank \(d\).
These conditions hold on a dense open set. The rank is at most \(p-1\).
The chosen points may depend on the fibre, line and order.

If a section has zero \(q\)-jet at all chosen points, so does its image
in \(E^{\otimes m}\). Apply the Schwarz lemma on complex lines through
each chosen point, using the polydisc of radius \(5/2\) about it.
The original unit polydisc lies within radius \(5/4\) of that point.
For the trivial norm the resulting factor is \(2^{-q-1}\), as one
sees by applying norm-one linear functionals. The global supremum
norm of the image is therefore at most \(C^{2m}2^{-q-1}\) times itself.
Choose \(2^A>C^2\) and \(q=\ceil{Am}\). The joint jet map is injective.

At each chosen point divide by a section nonvanishing there. This
preserves the jet rank. The resulting functions factor through the
system map, so the constant rank theorem makes them functions of
only \(d\) variables locally. Their \(q\)-jets span at most
\(\binom{q+d}{d}\) dimensions. Summing over the \(J\) points proves
the assertion.
\end{proof}

\subsection{Upper semicontinuity}
\begin{prop}\label{ordinary}
The loci in Theorem~\ref{mb} are closed in the ordinary topology.
\end{prop}
\begin{proof}
Take \(s_i\to s_0\) with \(L_i\in\cB_p(X_{s_i})\).
Use smooth Hermitian metrics on the relative \(p\)-forms and smooth
positive fibre volumes. Regard \(H^0(X_{s_i},L_i^d)\) as a subspace
of the \(d\)-th tensor power sections of the relative forms on that
fibre, with the induced \(L^2\) inner product. The inner product is
positive definite even if the inclusion degenerates at some points.

At any fixed \(d\), an orthonormal system of fixed finite size has a
subsequence converging locally uniformly in fibre coordinates to an
orthonormal system on \(X_{s_0}\). Indeed choose a finite collection of
relative polydiscs about the central fibre, with smaller polydiscs still
covering nearby fibres by properness. Mean-value bounds on the larger
ones and Montel's theorem give convergence on the smaller ones.
The transitions converge, and a partition of unity in those charts
gives convergence of the inner products. This works across jumps in
the dimension of the ambient section space.

With \(M\) as in Lemma~\ref{uniform}, choose a unit section
\(\sigma_i\) of \(L_i^M\) and pass to a limit \(\sigma\).
It is nonzero and lies pointwise in the closed power cone. It
determines a saturated line \(L\subset\Omega^p_{X_{s_0}}\) by
Lemma~\ref{sat}. Now fix \(k\ge1\). By \eqref{growth} we may take
\(\binom{k+p}{p}\) orthonormal sections of \(L_i^{Mk}\). On a
further subsequence obtain the same number of orthonormal limits.
The two-column minors of each section with \(\sigma_i^{\otimes k}\)
vanish. In the limit we obtain proportionality wherever \(\sigma\ne0\),
so every limit is a section of \(L^{Mk}\).

The line \(L\) was fixed before choosing \(k\), so \eqref{growth} holds
on the central fibre for every \(k\), even though the subsequences may
depend on \(k\). This growth contradicts Lemma~\ref{jetslem} if
\(\kappa(L)<p\). The Bogomolov bound gives equality. The locus for
each \(p\) is thus closed. By \eqref{max} the locus \(\{\ess\ge q\}\)
is a finite union of these closed sets for \(p\ge q\), for every
positive \(q\).
\end{proof}

\begin{cor}\label{maxline}
On the locus \(\ess(X_s)=p>0\), let \(L_s\) denote the unique maximal
Bogomolov line. For every fixed \(d>0\) the function \(s\mapsto
h^0(X_s,L_s^d)\) is upper semicontinuous there in the ordinary topology.
\end{cor}
\begin{proof}
The preceding limiting line must be the unique maximal line at the
limit point. Carry along any fixed number of orthonormal sections in
degree \(d\) on a sequence where they exist. To check that the limits
lie in its \(d\)-th power, compare the \(M\)-th tensor power of each
with \(\sigma_i^{\otimes d}\) and apply Lemma~\ref{sat}.
\end{proof}

\section{Recognition at one tensor order}\label{sec:finite}
For an embedded variety the jet estimate can be replaced by a bound
in terms of projective data. Let \(H\) be the hyperplane class of
\(X\subset\PP^N\), write \(D=\deg X\), and choose \(a>0\) such that
\(E_p^\vee(aH)\) is globally generated. If the ideal sheaf of \(X\)
is generated after twisting by \(\delta\), one may use
\(a=(N-n)\delta+2n\). Indeed, the twisted conormal bundle
\(N^\vee_{X/\PP^N}(\delta H)\) is generated. Taking determinants
and applying adjunction gives generation of
\(((N-n)\delta-N-1)H-K_X\), hence of \((N-n)\delta H-K_X\).
Now use \(E_p^\vee=\Omega_X^{n-p}\otimes K_X^{-1}\) and generation
of \(\Omega_X^1(2H)\) by restriction from projective space.

\begin{lem}\label{slice}
For a line \(L\subset E_p\) with \(\kappa(L)<p\),
\begin{equation}\label{upper}
                      h^0(X,L^m)\le D\binom{am+p-1}{p-1}.
\end{equation}
\end{lem}
\begin{proof}
Assume there are sections. Choose a nonzero map \(L\to\cO_X(aH)\)
using generation. The image of the rational map of \(|L^m|\) has
dimension \(d\le p-1\). A general linear section \(Y\) of dimension
\(p-1\) still maps dominantly to that image, even after excluding the
zero locus of the chosen map of lines. Indeed over the generic point
of the image the closure of the fibre has dimension \(n-d\ge n-p+1\).
Cutting it by \(n-p+1\) general hyperplanes leaves a nonempty slice
meeting the dense open where both maps are defined and the inclusion
is nonzero, since the boundary has smaller dimension. This holds for
general complex hyperplanes by the dimension theorem applied to the
incidence of slices. When \(p=1\) it suffices that one of the points
of \(Y\) lie in that open.

Restriction followed by the inclusion injects \(H^0(X,L^m)\) into
\(H^0(Y,\cO_Y(amH))\). In fact vanishing on the slice would put the
entire system image in the hyperplane corresponding to the section.
For a smooth general slice of dimension \(j\), the hyperplane exact
sequence bounds the increase in \(h^0\) from twist \(b-1\) to twist
\(b>0\) by the value at \(b\) on the next slice. Start at \(D\)
reduced points and use \(h^0(\cO)\le D\) at twist zero on each smooth
slice. Induction gives \(D\binom{b+j}{j}\), proving \eqref{upper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mc}, general criterion]
With \(M=M(p)\) as in Lemma~\ref{uniform}, choose \(k\) satisfying
\begin{equation}\label{cut}
            R=\binom{k+p}{p}> D\binom{aMk+p-1}{p-1},
                     \qquad m=Mk.
\end{equation}
Such a \(k\) exists by comparison of polynomial degrees. The conditions
in \eqref{inc} are closed by the rank minors and the equations of the
power cone. The zero evaluation is allowed. For a plane satisfying them
a nonzero member recovers a saturated line \(L\) by Lemma~\ref{sat}.
Every other member lies in \(H^0(X,L^m)\) by pointwise proportionality
on a dense open set. By \eqref{upper} and \eqref{cut} the line has
\(\kappa(L)\ge p\), hence equality. Conversely \eqref{growth} gives
such planes for each \(L\in\cB_p(X)\), and every such plane satisfies
\eqref{inc}. The union is disjoint since a nonzero section determines
the line.

At the largest successful \(p>0\) all planes come from the unique maximal
line. Their span is the whole \(H^0(X,L^m)\). Multiplication by the
\((k-1)\)-st power of a fixed nonzero section of \(L^M\) retains its
degree-\(M\) ratios in degree \(m\). Lemma~\ref{uniform} now gives
the entire core field. If all incidences are empty the core is a point.
\end{proof}

Locally on an analytic family the same argument works on each fibre
with \(J\binom{\ceil{AMk}+p-1}{p-1}\) on the right of \eqref{cut},
by Lemma~\ref{jetslem}.

\begin{proof}[Proof of Theorem~\ref{mc}, curve bases]
For \(p=1\) take \(m=42\), \(R=2\). Two independent sections in
a common line power have nonconstant ratio, hence force Iitaka
dimension at least one. Conversely, on a curve of orbifold general
type the rounded degree-\(42\) system from Lemma~\ref{uniform} is
very ample. In genus \(g\ge2\) its degree is at least
\(42(2g-2)\ge2g+1\). In genus one some orbifold point contributes
at least \(21\). On the projective line order the multiplicities
\(m_i\ge2\) increasingly. The condition
\(\sum_i(1-1/m_i)>2\) gives the following minimal possibilities,
with larger entries and additional points allowed.
\[
\begin{array}{c|ccccc}
 (m_i)&(2,3,7)&(2,4,5)&(3,3,4)&(2,2,2,3)&(2,2,2,2,2)\\ \hline
 -84+\sum_i\floor{42(1-1/m_i)}&1&1&3&7&21
\end{array}
\]
Indeed for three entries \(\sum_i1/m_i<1\), and for four at
least one order exceeds two. The degree is monotone in each entry.
Thus there are always two independent sections and the full system
generates the curve field by ratios. Pullback as in Lemma~\ref{uniform}
proves the claim, also for compact K\"ahler sources. The signature
\((2,3,7)\) has orbifold degree \(1/42\), so no smaller order gives
birationality for all these rounded base systems.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mb}, algebraic assertion]
Work over an affine open with a fixed projective embedding and constant
relative dimension. After finite stratification the degree is constant.
By relative generation in high degree we can bound the degree of
generators of the twisted ideal sheaves on the fibres uniformly. Flatness
ensures the fibre ideal is the restriction of the relative ideal.
Thus the integers in \eqref{cut} can be fixed on each stratum.

Stratify further so that the spaces of tensor sections in degree \(m\)
form a vector bundle commuting with base change to points. This follows
by generic cohomology and base change and Noetherian induction on the
remaining reduced closed subsets. On the product of the relative
Grassmannian with the family, failure of \eqref{inc} at a point is open
by evaluation. Its projection to the Grassmannian is open by smoothness.
The good planes therefore form a closed subset. Its image in the stratum
is closed by properness, giving a constructible subset of the base.

Pull back to a resolution of each irreducible component of the base.
Proposition~\ref{ordinary} applies there, and ordinary closedness descends
under the proper surjection. A constructible subset of a complex variety
closed in the ordinary topology is Zariski closed, since it contains a
dense Zariski open in each component of its closure and those opens are
also dense in the ordinary topology.
\end{proof}

\subsection{Analyticity of the loci}
\begin{proof}[Proof of Theorem~\ref{mb}, analytic assertion]
Fix a point of \(S\) and take \(m,R\) valid in a neighbourhood by
Lemmas~\ref{uniform} and~\ref{jetslem} and the local analogue of
\eqref{cut}. Write \(E=\Omega^p_{\cX/S}\) and
\(T=E^{\otimes m}\). On the given fibre choose a finite set of distinct
points detecting global sections of both \(T\) and \(T^{\otimes2}\).
Indeed, as long as a nonzero section vanishes on all chosen points,
adding a point where it is nonzero lowers the dimension of the kernel.
Extend the points to disjoint local sections \(a_j\) of the
submersion. The ideal of their union is flat over the base by the
ideal sequence. Upper semicontinuity for the two bundles tensored
with this ideal preserves injectivity of evaluation nearby.

The identities in \eqref{inc} can be checked at just these points.
A tensor in \(E^{\otimes m}\) is a pure power up to scalar, or zero,
if and only if it is symmetric and its flattening into the first
slot against the rest has rank at most one. Indeed a nonzero tensor
of that rank has first factor in a line, and symmetry forces that
line in every slot. Symmetry is tested by differences of permutations
on \(T\). The rank test is the vanishing of the difference between
the tensor square and its transform swapping the first slots of the
two copies. Proportionality of \(v,w\) is tested by
\(v\otimes w-w\otimes v=0\). These quadratic equations are sections
of \(T^{\otimes2}\). Purity on a basis and the pairwise rank tests
suffice, including at points of zero evaluation.

Set \(J=\bigoplus_j a_j^*T\) and work on the relative Grassmannian
\(\Gr_S(R,J)\), proper over \(S\). In a smooth chart choose a local
frame of the tautological plane. For each frame vector \(v=(v_j)\)
on that chart use the pulled-back family, denoting its projection by
\(\pi'\) and retaining the notation for the bundles and sections.
Form the sequence
\[
 0\longrightarrow K_v\longrightarrow T\oplus\cO
 \xrightarrow{\ (u,c)\mapsto(u|_{a_j}-c|_{a_j}v_j)_j\ }
 \bigoplus_j(a_j)_*a_j^*T\longrightarrow0.
\]
The map is surjective as a sheaf map by disjointness. Its source
and target are flat over the chart, hence so is \(K_v\), and the
sequence stays exact on each fibre. Global functions on a fibre
are constant. By injectivity of evaluation, a nonzero global section
of \(K_v\) on the fibre must have \(c\ne0\). Thus \(v\) lifts to
a global section of the fibre bundle \(T\) precisely when the fibre
of the family has \(h^0(K_v)\ge1\), with cohomology taken after
restriction.

For clarity, this last condition is analytic. Grauert's direct image
theorem gives bounded coherent cohomology for \(R\pi'_*K_v\).
Over the smooth chart it is locally represented by a finite complex
of vector bundles, by finite locally free resolution. Its derived
fibre computes the cohomology on the fibre. Indeed, resolve the
residue field by the Koszul complex of local parameters and apply
the projection formula. Flatness of \(K_v\) makes the pulled-back
complex tensored with \(K_v\) a resolution of the restriction.
The dimension of degree-zero cohomology is the middle rank minus
the sum of the ranks of the two adjacent maps. The desired condition
is therefore given by minors.

Impose liftability for all frame vectors and the indicated equations
at the marked points. These conditions are independent of frame, so
define a closed analytic subset of the Grassmannian. Its image is
closed analytic by Remmert's proper mapping theorem and is the
required locus by the fibrewise criterion. Finite unions give the
same conclusion for \(\{\ess\ge q\}\).
\end{proof}

\begin{cor}
In Corollary~\ref{maxline}, each locus \(h^0(X_s,L_s^a)\ge u\)
for \(a,u>0\) is relatively analytic on the stratum \(\ess=p\).
\end{cor}
\begin{proof}
Add a Grassmannian for a \(u\)-plane in degree \(a\), enlarging
the marked set to detect the tensors of degrees \(a\) and \(m+a\).
Impose liftability on this second plane as well. For every pair of
frame vectors \(v,w\) of degrees \(m,a\), require \(v\otimes w\)
to be unchanged by interchanging the first slot of \(v\) with each
slot of \(w\). Wherever \(v\) is nonzero and pure this places \(w\)
in the corresponding line power. Lemma~\ref{sat} extends membership
globally. These conditions project to an analytic locus by the same
argument, and on the stated stratum the maximal line is unique.
\end{proof}

\subsection{Two projective bounds}
\begin{prop}
For the data in Theorem~\ref{mc} with \(a,D\) as above, the equations
in \eqref{inc} on global sections can be checked by jets through order
\(2maD\) at any one point of \(X\).
\end{prop}
\begin{proof}
Generation of \(E_p^\vee(aH)\) embeds \(E_p\) in a direct sum of
copies of \(\cO_X(aH)\). Tensoring gives corresponding embeddings
in degrees \(m,2m\). A nonzero section of \(\cO_X(lH)\) has order
at most \(lD\) at the chosen point. Restrict to a general complete
intersection curve of hyperplanes through the point, smooth there
and with no component in the zero divisor, using \(X\) itself for
\(n=1\). Restriction cannot decrease the order and the total degree
is \(lD\). Apply this to each coordinate of the linear and quadratic
tensor identities above. The jets are taken of the equations.
\end{proof}

\begin{prop}
Write \(V=H^0(X,E_p^{\otimes m})\) and \(h=\dim V\).
For \(h<R\) the set \(\cB_p(X)\) is empty. Otherwise
\[
 \#\cB_p(X)\le \max\{2,h-R+1\}^{h-1},\qquad
 h\le\binom np^{\!m}D\binom{am+n}{n}.
\]
\end{prop}
\begin{proof}
For \([s]\in\PP(V)\) require pointwise purity and a kernel of
dimension at least \(R\) for
\[
 V\to H^0(X,E_p^{\otimes 2m}),\qquad
 t\longmapsto s\otimes t-t\otimes s.
\]
These conditions have defining equations of degrees at most
\(b=\max\{2,h-R+1\}\) by the preceding tests and rank minors.
Lemma~\ref{sat} identifies the kernel with \(H^0(X,L^m)\) for
the line of \(s\). By Theorem~\ref{mc} the locus is the disjoint
union of the linear spaces \(\PP H^0(X,L^m)\) for \(L\in\cB_p(X)\).
This union is finite by \cite[Corollary~B]{BJR}, so these spaces
are the irreducible components.

Start with projective space and keep any component already contained
in the locus. Cut each remaining positive-dimensional component by
a defining equation nonzero on it. By B\'ezout the sum of degrees
increases by a factor at most \(b\) at each step. After \(h-1\)
steps discard surplus points. Every component of the locus is covered,
giving the first bound. For the second, contract with tensor products
of \(\binom np\) generically independent sections of \(E_p^\vee(aH)\)
and apply the hyperplane bound from Lemma~\ref{slice} on \(X\).
\end{proof}

\section{Recovering the core field from rational tensors}\label{sec:dictionary}
For smooth connected projective \(X\) put \(K=\C(X)\) and
\(K_c=c_X^*\C(C(X))\subset K\). This subfield recovers the core up to
birational equivalence. We describe a second way of finding it. This
one avoids the uniform integer \(M(p)\) but uses a countable family of
regularity questions.

Choose a model \(X_k\) over a countable algebraically closed subfield
\(k\subset\C\), for example the algebraic closure in \(\C\) of the
field generated over \(\Q\) by coefficients of defining equations.
Consider all lists
\[
       1\le p\le n,\quad F=(f_1,\ldots,f_p),\quad
       0\ne a\in k(X_k),\quad m\in\Z_{>0}
\]
with \(f_i\in k(X_k)\) algebraically independent over \(k\). Write
\begin{equation}\label{sigma}
 \omega_F=\dd f_1\wedge\cdots\wedge\dd f_p,\qquad
 \Sigma=a(1,f_1,\ldots,f_p)\,\omega_F^{\otimes m}
             \ \in\ \big((\Omega_X^p)^{\otimes m}\big)^{\oplus(p+1)}
\end{equation}
where the last expression denotes a rational section. Call a list
successful if all components of \(\Sigma\) extend holomorphically on
\(X\).

\begin{thm}\label{dict}
The largest successful \(p\), with empty maximum zero, is \(\ess(X)\).
For any maximal successful list of positive length,
\[
               K_c=\acl_K\C(f_1,\ldots,f_p),
\]
where \(\acl_K\) means relative algebraic closure inside \(K\).
When there is no successful list, \(K_c=\C\).
\end{thm}
\begin{proof}
Let \(L\) be the saturation of the line generated by \(\omega_F\).
Lemma~\ref{sat} puts the components of a regular \(\Sigma\) in
\(H^0(X,L^m)\). Their ratios include the \(f_i\), so the image has
dimension at least \(p\). The Bogomolov bound gives equality.
The associated fibration factors through the core, hence all \(f_i\)
belong to \(K_c\).

Conversely let \(\ess(X)=p>0\) and let \(L\) be the core line.
Initially work over \(\C\). By the definition of Iitaka dimension
choose sections \(s_0,\ldots,s_p\) in some common degree \(m\) with
the ratios \(f_i=s_i/s_0\) algebraically independent. These functions
come from the core base and give a generically finite separable map
there. Thus \(\omega_F\) generates the core line rationally. Writing
\(s_0=a\omega_F^{\otimes m}\) gives the required regular tuple.

To descend existence, present the complex functions by quotients of
homogeneous polynomials of equal degree and spread their coefficients
over a finitely generated integral \(k\)-subalgebra of \(\C\).
Global sections of the ambient tensor bundle commute with field
extension. Adjoin the coordinates of our regular tensor sections in
a fixed \(k\)-basis. The equalities with \eqref{sigma} persist after
clearing denominators on a dense affine chart. On a nonempty open
of the parameter scheme all required denominators, \(a\) and
\(\omega_F\) remain nonzero at the generic point of \(X_k\), by
keeping a nonzero coefficient for each in fixed finite-dimensional
spans. A \(k\)-point of this open exists by the Nullstellensatz.
Nonvanishing of \(\omega_F\) gives algebraic independence in
characteristic zero. This proves existence at the required length.

At that length \(K_c\) is algebraic over \(\C(F)\) by equality of
transcendence degrees. Connected general fibres make \(K_c\) relatively
algebraically closed in \(K\) by Stein factorisation. These two
observations give the field assertion.
\end{proof}

\begin{ex}
The multiplier \(a\) is essential. On a curve of genus at least two,
\((\dd f)^m\) has poles for every nonconstant rational \(f\).
For large \(m\), Riemann--Roch gives a nonzero section of
\(mK_X-(f)_\infty\). Dividing it by \((\dd f)^m\) gives an admissible
weight. Exterior degree also matters. If \(g(C)\ge2\), projection is
the core of \(C\times\PP^1\) by \eqref{criterion}, although restriction
to the ruling kills all positive pluricanonical sections.
\end{ex}

\subsection{How this tests the example}
For the family of Theorem~\ref{ma}, choose a basis \(\eta_0,\eta_1\)
of the two-dimensional system in Section~\ref{sub:tensors}.
Let \(u=\eta_1/\eta_0\), a coordinate on the base, and write
\(\eta_0=\alpha(\dd u)^2\). The tuple \eqref{sigma} with
\(p=1,\ m=2,\ f_1=u\circ f_t,\ a=\alpha\circ f_t\) is exactly
\((f_t^*\eta_0,f_t^*\eta_1)\). It is regular precisely at \(t=0\).
The fields of definition can be enlarged by finitely many coefficients
on each fibre. Thus the regularity test has a concrete instance in which
the same base differentials detect the jump. The appendices give three ways to observe
regularity. The first tests a labelled distribution, the second counts
occupied cells, and the third recovers a subspace, allowing cancellation
between tensors.

\appendix
\section{A labelled entropy test for regularity}\label{app:entropy}

\subsection{The observations}
Fix a smooth positive probability density on \(X\) and a smooth Hermitian
metric. On finitely many relatively compact coordinate patches choose
smooth orthonormal complex tangent frames \(v_1,\ldots,v_n\). Choose a
patch measurably at the sampled point \(x\). At precision \(b\ge1\) put
\[
            t_b=2^{-b^2},\qquad R_b=2^b,\qquad
            x_i=\exp_x(t_bv_i)\quad(1\le i\le n).
\]
In this appendix \(t_b\) is a step size. We use the real tangent vector
representing the given complex velocity for the exponential map of the
underlying Riemannian metric. In particular the directional derivative
of a holomorphic \(f\) is \(\dd f(v_i)\).

In a fixed projective embedding select an index of largest absolute
homogeneous coordinate at \(x\), breaking ties by index. Record that
index and the affine coordinates of \(x,x_1,\ldots,x_n\) in the
corresponding chart, rounding real and imaginary parts to mesh \(t_b^3\).
These coordinates are uniformly bounded for large \(b\) by compactness.
The resulting input law is common to all lists in Section~\ref{sec:dictionary}.

For each list fix polynomial quotient representatives on each chart,
with denominators nonzero as rational functions on \(X\). Subscripts
\(b\) on evaluations indicate that they use the rounded records. Form
\begin{align*}
 M_b&=\left[\frac{F_b(x_i)-F_b(x)}{t_b}\right]_{i=1}^n
                  \quad\text{with the differences as columns},\\
 A_b&=1+\abs{a_b(x)}(1+\norm{F_b(x)}^2)^{1/2}
                                \det(M_bM_b^*)^{m/2}.
\end{align*}
Multiply \(A_b\) by an independent uniform complex number \(U\) in
the unit disc, and report the floors of the real and imaginary parts.
Combine cells with either index outside \([-R_b,R_b]\) into one overflow
symbol. Failed evaluations, including a zero denominator, give the zero
cell. For the resulting finite law \(P_b\) define
\[
                 H_{1/2}(P_b)=2\log\sum_z\sqrt{P_b(z)} .
\]
All logarithms are natural. Randomisation spreads a large amplitude
over a two-dimensional disc.

\begin{thm}\label{entropy}
For each fixed list one has
\[
      \sup_b H_{1/2}(P_b)<\infty
               \quad\Longleftrightarrow\quad \Sigma\text{ is regular}.
\]
Consequently the labelled boundedness answers, together with the
function field and the lists, recover \(K_c\) by Theorem~\ref{dict}.
\end{thm}

\subsection{Errors in finite differences}
Let \(A=1+\norm{\Sigma(x)}\) off the poles, using the induced metric
and the orthogonal direct sum. The Gram determinant formula gives
\(A=1+\abs{a}(1+\norm F^2)^{1/2}\norm{\omega_F}^m\).
Let \(Q_b\) be the law obtained from \(AU\) by the same cell rule.

\begin{lem}\label{approx}
For each fixed list,
\(H_{1/2}(P_b)-H_{1/2}(Q_b)=o(1)\).
More generally for any fixed finite collection of rational covariant
tensors, evaluations on the frames and their squared norms can be
measured with error \(O(t_b^\eta)\) outside a set of probability
\(O(t_b^\eta)\) for some \(\eta>0\). This last estimate permits
coordinate errors of size \(O(t_b^{1+\nu})\) for any fixed \(\nu>0\).
\end{lem}
\begin{proof}
Write \(t=t_b\). On the compact part of each chart in use, a fixed
denominator \(q\) satisfies \(\Pr(\abs q<s)=O(s^\delta)\) for some
\(\delta>0\), with probability restricted to that chart. To see this,
resolve its zero divisor \cite{Hir}. In finitely many local charts
the pullback is a monomial times a unit. A sufficiently small inverse
power is integrable against the pulled-back smooth density, which is
locally bounded. Apply Markov's inequality and take a finite union.

Discard points at which a required denominator at \(x\) has modulus
below \(t^\eps\) for a small \(0<\eps<1\). This costs \(O(t^{\eps\delta})\).
Bounded first derivatives keep those denominators above \(t^\eps/2\)
along the short paths and the rounding segments. On these sets the
quotient rule bounds derivatives through order two by \(O(t^{-C\eps})\)
for a constant depending on the expressions. Taylor's formula, including
division by \(t\) in the differences, gives error
\(O(t^{\min(1,\nu)-C\eps})\) under the indicated perturbations.
For the determinant factor use the Euclidean norm of the vector of
\(p\)-minors, raised to power \(m\). The remaining operations have
Lipschitz bounds of at most polynomial growth on bounded balls.
The same argument applies to rational tensors by writing them in the
differentials of a separating transcendence basis and computing those
differentials by differences. Decrease \(\eps\) to absorb all fixed
powers, obtaining the asserted \(\eta\).

Uniform disc laws of radii at least one have total variation distance
at most twice the difference of their radii in absolute value. Mixing
and passing to cells thus give \(\norm{P_b-Q_b}_1=O(t^\eta)\).
Cauchy--Schwarz and the alphabet size \(O(R_b^2)\) bound the change
in the square-root sum by \(O(R_b t^{\eta/2})=o(1)\). Both sums are
at least one, proving the entropy estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{entropy}]
If \(\Sigma\) is regular, \(A\) is bounded by compactness. Otherwise
it has a divisorial pole, by extension in codimension two. Near a
general smooth point of a pole of order \(d\ge1\) we have
\(A\asymp\abs{z_1}^{-d}\) in a normal coordinate. Here and below
\(\asymp\) denotes upper and lower bounds by positive constant multiples.
For large \(r\) a shell \(3r\le A\le Cr\), for a suitable fixed \(C>3\),
has probability at least a constant times \(r^{-2/d}\). Each whole unit
cell in the annulus \(r\le |z|\le2r\) then has probability at least a
constant times \(r^{-2-2/d}\) for the disc mixture. There are
\(\asymp r^2\) such cells. Their contribution to the square-root sum
is at least a constant times \(r^{1-1/d}\). Even at \(d=1\) the sum
over disjoint dyadic annuli below \(R_b/2\) diverges. Apply
Lemma~\ref{approx} in both cases.
\end{proof}

No bound on the search length or the required precision follows.
With the exact boundedness predicate, the largest successful length
among the first \(N\) lists in any enumeration eventually stabilises at
\(\ess(X)\). Labels matter because they specify the functions generating
the field. The existence of a countable model does not supply effective
arithmetic for arbitrary complex coefficients.

\subsection{Growth in the presence of poles}\label{sec:poles}
For a fixed rational tensor \(\xi\), possibly a finite tuple, principalise
the fractional ideal of its local components, including denominators,
on a log resolution \(\rho\) with the Jacobian divisor included
\cite{Hir}. For related resolution methods see \cite{VZ}. In finitely
many local charts
\begin{equation}\label{mono}
 \norm{\rho^*\xi}\asymp\prod_i|z_i|^{-d_i},\qquad
                 \rho^*\dd\mu\asymp\prod_i|z_i|^{2k_i}\dd V .
\end{equation}
The norm is in the pulled-back bundle, before applying any differential
of \(\rho\). The integers \(d_i\) may have either sign. For a tensor
with a pole define
\[
                   s=\min_{d_i>0}\frac{k_i+1}{d_i}
\]
over the divisors of the resolution, and let \(\ell\) be the largest
number of minimising components through a common point. A strict
transform of a pole gives \(0<s\le1\).

\begin{prop}\label{tails}
For \(Y=\norm{\xi(x)}^2\) with a pole,
\begin{equation}\label{tail}
             \Pr(Y>y)\asymp y^{-s}(\log y)^{\ell-1}
             \qquad(y\to\infty).
\end{equation}
For \(\xi=\Sigma\) and \(R=R_b\) the corresponding entropy satisfies
\[
 H_{1/2}(P_b)=
 \begin{cases}
  2(1-s)\log R+(\ell-1)\log\log R+O(1)&s<1,\\
  (\ell+1)\log\log R+O(1)&s=1 .
 \end{cases}
\]
\end{prop}
\begin{proof}
Use \(v_i=-2d_i\log|z_i|\) for \(d_i>0\), translating the lower
endpoints to zero. For an upper bound the factors with \(d_i\le0\)
are bounded. The positive variables have, up to constants, product
exponential density with rates \((k_i+1)/d_i\). The sum of \(j\)
variables of minimal rate \(s\) has density proportional to
\(e^{-sv}v^{j-1}\) by simplex volume. Convolution with the faster
variables preserves this tail order since they have finite exponential
moment at \(s\). Charts without a minimising component decay faster.
For the lower bound take a chart realising \(\ell\) and keep the other
variables in fixed interior annuli. This gives \eqref{tail}.

Consequently \(\Pr(A>r)\asymp r^{-2s}(\log r)^{\ell-1}\).
Subtract the tail at a sufficiently large fixed multiple of \(r\)
to obtain a matching shell bound. The density per unit area of \(AU\)
at radius \(r\) is
\(\Exp[\mathbf 1_{\{A\ge r\}}/(\pi A^2)]\), hence comparable to
\(r^{-2-2s}(\log r)^{\ell-1}\). A dyadic annulus contributes
\(\asymp r^{1-s}(\log r)^{(\ell-1)/2}\) to the square-root sum.
Sum up to constant multiples of \(R\) using inscribed and circumscribed
discs for the square of retained cells. Overflow contributes at most one.
Taking twice the logarithm and using Lemma~\ref{approx} proves the formula.
\end{proof}

For a single smooth simple pole with nonvanishing leading coefficient
and no other singularities, the density is comparable to \(r^{-4}\)
at infinity. The uncapped lattice law has finite Shannon entropy,
whereas its capped order-\(1/2\) entropy is \(2\log\log R+O(1)\).
Strict positivity of the sampling density is relevant. A density
vanishing like \(|z|^{2a}\), \(a>0\), at the only simple pole on a
curve can make the annular square-root masses \(O(r^{-a})\) and
their dyadic sum finite. The rates also depend on the model. Blowing
up the crossing of two simple poles of a rational function can create
a double pole controlling the rate for a fresh smooth positive volume
upstairs. Regularity itself is preserved by smooth birational change,
by pullback and extension away from codimension two.

\begin{rmk}[Computational mess and a retained copy]\label{rmk:mess}
Computational mess is the mutual information between output \(M\) and
workspace \(W\) \cite[Eq.~(1.1)]{Sta}. Using natural logarithms, consider
the classical R\'enyi analogue \(J_\alpha=D_\alpha(P_{MW}\Vert P_M\otimes P_W)\).
If \(M\) has finite law \(P\) and \(W\) is a perfect copy, the joint law
is diagonal. For \(0<\alpha<2\), \(\alpha\ne1\), we obtain
\[
 J_\alpha=\frac1{\alpha-1}\log
   \sum_{z:P(z)>0}P(z)^\alpha\bigl(P(z)^2\bigr)^{1-\alpha}
   =H_{2-\alpha}(P).
\]
For a retained copy of the reported cell, \(J_{3/2}=H_{1/2}(P_b)\).
Thus Theorem~\ref{entropy} characterises regularity by boundedness of
\(J_{3/2}\) in this implementation. It gives no lower bound on the
mess required to sample \(P_b\).
\end{rmk}

\begin{cor}[The threshold in the R\'enyi order]\label{threshold}
For \(0<q<1\) put \(H_q(P)=(1-q)^{-1}\log\sum_z P(z)^q\).
With a pole as in Proposition~\ref{tails}, set \(q_*=1/(1+s)\).
For \(R=R_b\) we have
\[
 H_q(P_b)=
 \begin{cases}
 \displaystyle\frac{2-2q(1+s)}{1-q}\log R+
       \frac{q(\ell-1)}{1-q}\log\log R+O(1)&q<q_*,\\[5pt]
 \displaystyle\frac{1+q(\ell-1)}{1-q}\log\log R+O(1)&q=q_*,\\[5pt]
 O(1)&q>q_* .
 \end{cases}
\]
For the disc observation of rational tensors, including functions, \(1/2\)
is the largest order in this range for which boundedness detects
regularity universally.
\end{cor}
\begin{proof}
For the ideal law the dyadic annulus of radius \(r\) contributes
\(\asymp r^{2-2q(1+s)}(\log r)^{q(\ell-1)}\) to the power sum,
by the cell density in Proposition~\ref{tails}. Summing over annuli
gives the formula, since overflow adds at most one. By
\(\abs{x^q-y^q}\le\abs{x-y}^q\) for nonnegative \(x,y\) and
Lemma~\ref{approx}, the error in the power sum is
\(O(R_b^{2(1-q)}t_b^{q\eta})=o(1)\). The sum is at least one.
The same comparison works for a regular tensor, whose ideal law
has bounded support. Since \(s\le1\), all poles are detected for
\(q\le1/2\), while a rational function with a single simple pole
on \(\PP^1\) has \(s=1\) and defeats every larger order.
\end{proof}

In Remark~\ref{rmk:mess} the corresponding universal range is
\(3/2\le\alpha<2\). Division by \(\log 2\) converts the values
in nats to bits.

\section{Counting occupied cells}\label{app:occupied}
For a fixed rational covariant tensor \(\xi\), allow finite direct sums
and set \(Y=\norm{\xi(x)}^2\). At stage \(b\) take \(N=2^b\)
independent observations with the records of Appendix~\ref{app:entropy}.
Independence across stages is unnecessary. For each observation compute
the measured squared norm \(Y_b\), using zero on failure. Let \(K_b\)
be the number of distinct integers among the \(N\) outputs
\(\min\{N,\floor{Y_b}\}\). Its logarithm is the empirical R\'enyi
entropy of order zero. This statistic needs no auxiliary disc draw.

\begin{thm}\label{occupied}
Almost surely \(K_b\) is eventually bounded for a regular tensor.
For a tensor with poles it satisfies, almost surely,
\begin{equation}\label{occ}
        \log K_b=\frac{\log N+(\ell-1)\log\log N}{1+s}+O(1).
\end{equation}
The assertions hold simultaneously for each member of a fixed countable
dictionary on the same samples and allow the input perturbations of
Lemma~\ref{approx}.
\end{thm}
\begin{proof}
For each fixed tensor, \(\sum_b2^b2^{-\eta b^2}<\infty\).
The union bound and Borel--Cantelli applied to Lemma~\ref{approx}
show that eventually all errors in a stage are at most one almost
surely. The clipped integer parts differ by at most one. Each occupied
cell before perturbation can account for at most three afterwards,
and conversely. We can work with exact squared norms. Compactness
settles the regular case.

For a pole write \(h=\ell-1\). The tail bound \eqref{tail} alone
would permit concentration on a sparse set of integers. We show that
for every large integer \(j\),
\begin{equation}\label{cell}
             \Pr(j\le Y<j+1)\ \gg\ j^{-s-1}(\log j)^h ,
\end{equation}
where \(\gg\) denotes a lower bound up to a positive constant.
In a chart with \(\ell\) minimisers keep the remaining coordinates in
compact interior annuli of positive measure. With
\(v_i=-2d_i\log|z_i|\) on those minimisers, the volume is comparable to
\(e^{-s\sum v_i}\prod_i\dd v_i\) times angular and remaining volume.
Principalisation gives
\[
     \log Y=\sum_{i=1}^{\ell}v_i+B,\qquad
       B=O(1),\qquad \frac{\partial B}{\partial v_1}
                             =O(e^{-v_1/(2d_1)}).
\]
Indeed the remaining squared norm is a smooth positive factor after
extracting the monomial, so its radial derivative is bounded. Take all
\(v_i\) above a fixed sufficiently large constant. The derivative of
\(\log Y\) in \(v_1\) then lies between \(1/2\) and \(2\).
Restrict the sum of \(v_2,\ldots,v_\ell\) to at most \((\log j)/2\).
The available volume for them is comparable to \((\log j)^h\),
interpreted as one for \(\ell=1\). The interval
\([\log j,\log(j+1))\) has preimage of length \(\gg1/j\) in \(v_1\),
uniformly in these choices. On it \(\sum v_i=\log j+O(1)\).
Integration proves \eqref{cell}.

Put \(z=N^{1/(1+s)}(\log N)^{h/(1+s)}\). Then \(z=o(N)\) and
\(Nz^{-s}(\log z)^h\asymp z\). There are at most \(\ceil z\)
nonnegative integers below \(z\). The number of observations with
\(Y\ge\floor z\) is binomial of mean and variance \(O(z)\).
Chebyshev's inequality therefore gives the upper bound \(O(z)\)
outside probability \(O(1/z)\).

For the lower bound consider integers between \(z\) and \(2z\), below
the clipping threshold for large \(N\). Each has probability at least
\(c/N\) by \eqref{cell}, so its occupancy probability is at least
\(1-e^{-c}\). For two cells of masses \(u,v\) the covariance of the
occupancy indicators is
\[
               (1-u-v)^N-(1-u)^N(1-v)^N\le0.
\]
The number occupied there has mean \(\gg z\) and variance \(O(z)\).
A second Chebyshev estimate gives failure probability \(O(1/z)\),
summable along \(N=2^b\). Borel--Cantelli gives \eqref{occ}. Intersect
the probability-one events for a fixed countable dictionary.
\end{proof}

The counting step is an infinite-occupancy argument of the kind
surveyed in \cite{GHP}. For a smooth simple pole it yields order
\(\sqrt N\) occupied cells. In general the leading and next logarithmic
scales in \eqref{occ} determine \(s\) and then \(\ell\).
For each fixed list in Section~\ref{sec:dictionary}, the rule \(K_b<b\)
is eventually correct almost surely. This gives no uniform stopping
time. For example, scaling a tensor with a pole by a sufficiently small
nonzero constant can make all its undithered cells zero with arbitrarily
high probability for any prescribed finite collection of stages.

\section{Recovering a space of regular tensors}\label{app:gram}

Testing a basis one tensor at a time loses cancellations. On \(\PP^1\),
for example, the two functions \(z,z+1\) have a pole, but their
difference is regular. Here we use one matrix for all coefficient
vectors, including those chosen after inspecting the data.

\subsection{A finite ambient space}
For \(E_p=\Omega_X^p\) take \(a,H\) as in Section~\ref{sec:finite}.
Choose \(r=\rk E_p\) global sections \(u_i\) of \(E_p^\vee(aH)\)
independent at the generic point, and \(0\ne v\in H^0(X,\cO_X(aH))\).
Let \(e_j\) be the dual rational frame, so \(u_i(e_j)=\delta_{ij}v\).
For any \(m>0\) put
\[
 V=\sum_{I=(i_1,\ldots,i_m)}
        \frac{H^0(X,\cO_X(maH))}{v^m}
                e_{i_1}\otimes\cdots\otimes e_{i_m}.
\]
Here the numerator is a space of sections and division by \(v^m\)
gives rational functions. Contracting a holomorphic tensor against
the \(u_{i_j}\) gives a section of \(\cO_X(maH)\). Thus the regular
subspace of \(V\) is precisely \(H^0(X,E_p^{\otimes m})\).
The construction requires no advance knowledge of a Bogomolov line.

\subsection{A spectral bound}
More generally, take any finite-dimensional space \(V\) of rational
covariant tensors of a fixed bundle, give it a coefficient inner product
and let \(\cH\subset V\) be the regular subspace. At stage \(b\), with
\(N=2^b\) as before, evaluate a fixed orthonormal basis using the
approximate frames and rational expressions from Lemma~\ref{approx}.
Extend by linearity, setting the entire evaluation to zero on failure
of any required denominator. Denote the resulting operator on observation
\(j\) by \(T_{bj}\) in frame coordinates. Define
\[
                 G_b=\frac1N\sum_{j=1}^N T_{bj}^*T_{bj}.
\]
For a subspace \(W\) of \(V\) let \(P_W\) denote orthogonal projection.

\begin{thm}\label{gram}
Let \(q=\dim\cH\). Almost surely the first \(q\) eigenvalues of \(G_b\)
in increasing order are eventually bounded and all remaining eigenvalues
are eventually at least \(c\log N\) for some \(c>0\).
The spectral subspace \(\wh{\cH}_b\) below \(\sqrt{\log N}\) therefore
has dimension \(q\) eventually, and almost surely
\begin{equation}\label{rate}
            \norm{P_{\wh{\cH}_b}-P_{\cH}}=O((\log N)^{-1/2}).
\end{equation}
\end{thm}
\begin{proof}
Use exact evaluation \(T(x)\) first. On \(\cH\) the operator norm
is bounded by compactness. Suppose \(\cH^\perp\ne0\). For each of
the finitely many prime poles of a basis take a small polydisc at a
general smooth point, away from all other poles. Take these boxes
disjoint. In holomorphic bundle frames consider the negative Laurent
coefficients in the normal coordinate \(z_1\). If they vanish on
smaller transverse polydiscs at all these primes the tensor is regular,
by analytic continuation along the divisors and extension in codimension
two. Thus the sum of their squared \(L^2\) norms on the transverse
polydiscs has a strictly positive minimum on the unit sphere of
\(\cH^\perp\).

In these boxes retain only \(N^{-\delta}<|z_1|<r_0\) for a fixed
small \(r_0>0\). Smooth volume and bundle metric are uniformly comparable
to the Euclidean ones there. Angular integration in the Euclidean
frames separates the Laurent coefficients. Already the pole of order
one contributes the divergent factor
\(\int_{N^{-\delta}}^{r_0}\dd r/r\). Higher poles contribute at least
as much for \(r_0<1\). For each fixed \(\delta>0\) the expectation of
the Gram form restricted to the retained boxes therefore dominates
\(c_1\log N\) times the identity on \(\cH^\perp\) for all large \(N\).

If \(d\) is the largest pole order in these boxes, each entry of the
restricted summand is \(O(N^{2d\delta})\). Choose \(0<\delta<1/(4d)\).
For the empirical average an entrywise error greater than one has
probability \(O(N^{4d\delta-1})\) by Chebyshev's inequality. This is
summable for \(N=2^b\). In fixed dimension an eventual bounded error
in operator norm follows. The full exact Gram form dominates the
restricted one since the omitted terms are positive semidefinite.

Let \(A_b\) be the stacked measured evaluation operator divided by
\(\sqrt N\), so \(G_b=A_b^*A_b\). By Lemma~\ref{approx} and the union
bound used in Theorem~\ref{occupied}, eventually the evaluation errors
on the finite basis are at most one on every observation, almost surely.
The error of the scaled stacked operator is then bounded, irrespective
of the magnitudes of the original evaluations. Thus
\[
       \norm{A_b|_{\cH}}\le C,\qquad
       \norm{A_bw}\ge c_2\sqrt{\log N}\norm{w}
                             \quad(w\in\cH^\perp).
\]
The min--max principle proves the eigenvalue assertions. If \(u+w\)
is a unit vector in the bottom \(q\)-space, decomposed according to
\(\cH\oplus\cH^\perp\), then \(\norm{A_bw}\le2C\). This gives
\(\norm w=O((\log N)^{-1/2})\). For equal-dimensional spaces the
largest such distance is the operator norm distance of the projections,
by principal angles. The endpoint cases \(q=0,\dim V\) follow from
the applicable one-sided bound.
\end{proof}

\begin{cor}
If \(\Exp\norm{T(x)}^{1+\eps}<\infty\) for some \(\eps>0\), the
projector error in \eqref{rate} is \(O(1/\log N)\) almost surely.
This applies, for example, when all basis tensors have at most
simple poles along a common simple normal crossing divisor.
\end{cor}
\begin{proof}
Reduce \(\eps\) to at most one. For the \(N\) observations the
chance that any exact norm exceeds \(N\) is \(O(N^{-\eps})\).
Truncating at \(N\) gives a second moment \(O(N^{1-\eps})\)
and variance \(O(N^{-\eps})\) for the empirical average.
Chebyshev and dyadic summation therefore give an eventually bounded
empirical first moment. The evaluation errors are uniformly bounded
eventually by Lemma~\ref{approx} and the same union bound as above.

In the splitting \(\cH\oplus\cH^\perp\), the off-diagonal block of
\(G_b\) is then bounded, since measured evaluation on \(\cH\) is
uniformly bounded. The lower-right block \(D_b\) dominates
\(c\log N\) times the identity by the proof of Theorem~\ref{gram}.
For each bottom eigenvector with bounded eigenvalue \(\lambda\),
the second block equation bounds its \(\cH^\perp\) component by a
constant times \(\norm{(D_b-\lambda I)^{-1}}=O(1/\log N)\).
The dimension is fixed, so this bounds the projector error.
The example follows by local integrability of
\(\prod_i |z_i|^{-1-\eps}\) for \(0<\eps<1\).
\end{proof}

\subsection{From subspaces to the core}
Use the ambient spaces just constructed for the finitely many
\(p\) and the integers in \eqref{cut}. In each case and for
\(R\le u\le\dim V\), let \(\mathcal P_u\subset\Gr(u,V)\) impose
\eqref{inc} at the generic point, allowing poles. This is closed.
In a Grassmannian chart apply the minors and power equations to the
basis and a formal linear combination, clear fixed denominators, and
equate the coefficients in the formal variables to zero. The finitely
many rational functions occurring in those coefficients lie in a
finite-dimensional complex span, so one obtains ordinary algebraic
equations by expanding in a basis of this span. For a plane in \(\cH\)
the generic conditions continue everywhere.

\begin{cor}\label{est}
Given the algebraic data, a valid \(M(p)\) and the observations above,
accept a pair \(p,u\) when
\[
       \inf_{W\in\mathcal P_u}\norm{(1-P_{\wh{\cH}_b})P_W}
                       \le(\log N)^{-1/4} .
\]
An empty infimum is \(+\infty\), and dimensions outside the allowed
range are rejected. Almost surely the largest \(p\) accepted at \(u=R\)
eventually equals \(\ess(X)\), with default zero. At a positive maximal
\(p\) the largest accepted \(u\) eventually equals \(h^0(X,L^m)\) for
the core line \(L\), and the corresponding approximate minimisers with
error tending to zero converge to \(H^0(X,L^m)\).
\end{cor}
\begin{proof}
If a feasible plane lies in \(\cH\), \eqref{rate} gives eventual
acceptance. Otherwise compactness gives a positive minimum distance
for the true projector whenever the feasible set is nonempty.
The infimum changes by at most the projector error. There are only
finitely many pairs to test, so the decisions are eventually correct
by Theorem~\ref{mc}. For the maximal \(p,u\), every subsequential
limit of the indicated planes is regular, satisfies \eqref{inc}, and
has the full dimension of the space of sections of the unique maximal
line. Hence there is only one limit.
\end{proof}

The same decisions hold for optimisation error \(o((\log N)^{-1/4})\)
with emptiness determined exactly. The limit gives the core field by
Theorem~\ref{mc}. This conclusion requires the algebraic incidence
data and does not identify exact complex coefficients at a finite
stage. It gives neither a bound on bit complexity nor a guarantee for
observations along a single path.

At \(p=n\), taking a countable intersection of probability-one events
recovers \(H^0(X,mK_X)\) in the limit for each \(m\). A rational
volume form identifies the coefficient spaces in \(K\), where
multiplication recovers the canonical ring, the plurigenera and
\[
                 \vol(K_X)=\limsup_{m\to\infty}
                      \frac{n!}{m^n}h^0(X,mK_X).
\]
The sample limit is taken separately for each \(m\). For any specified
saturated line one can impose rational proportionality to its powers
on the exact limiting spaces, using Lemma~\ref{sat}.

\section*{Methodology}
OpenAI's ChatGPT (Codex) assisted in combining two earlier drafts,
developing the arguments and extensions, checking proofs and references,
and producing the \LaTeX{} source and diagram. The proofs have not
been formally verified.

\end{document}